\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Capped Red-and-Black: Obstructions and the b <= 50 Census},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 60G40, 91A60, 60J10, 68V20},
  pdfkeywords={red-and-black, bold play, house limit, Bellman excess, Schweinsberg criterion, Lean 4, formal verification}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\newtheorem{observation}[theorem]{Observation}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Db}{\mathcal{D}_b}
\newcommand{\sbold}{s_{\mathrm{bold}}}
\newcommand{\wb}{\bar{w}}
\newcommand{\Btrap}{B_{\mathrm{trap}}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\pop}{\operatorname{popcount}}

\newcommand{\Wopt}{W_{\mathrm{opt}}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Gcal}{\mathcal{G}}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{box_q3_d2}{243/85664}{%
  \ifstrequal{#1}{box_q3_d4}{81/86366}{%
  \ifstrequal{#1}{box_q4_d2}{729/663494}{%
  \ifstrequal{#1}{box_q4_d4}{1944/5321641}{%
  \ifstrequal{#1}{box_q5_d2}{2187/5760320}{%
  \ifstrequal{#1}{box_q5_d4}{729/5765180}{%
  \ifstrequal{#1}{c100_nontrivial}{1423}{%
  \ifstrequal{#1}{c100_obst_pct}{48.5}{%
  \ifstrequal{#1}{c100_obst_q2}{151}{%
  \ifstrequal{#1}{c100_obst_q3}{539}{%
  \ifstrequal{#1}{c100_obstructed}{690}{%
  \ifstrequal{#1}{c100_wit_q2}{354}{%
  \ifstrequal{#1}{c100_wit_q3}{379}{%
  \ifstrequal{#1}{c100_witness}{733}{%
  \ifstrequal{#1}{c50_even_r}{106}{%
  \ifstrequal{#1}{c50_fam1}{22}{%
  \ifstrequal{#1}{c50_fam2}{10}{%
  \ifstrequal{#1}{c50_gt_half}{386}{%
  \ifstrequal{#1}{c50_lean_obstructed}{33}{%
  \ifstrequal{#1}{c50_new}{210}{%
  \ifstrequal{#1}{c50_nontrivial}{338}{%
  \ifstrequal{#1}{c50_obst_pct}{46.2}{%
  \ifstrequal{#1}{c50_obstructed}{156}{%
  \ifstrequal{#1}{c50_pairs}{724}{%
  \ifstrequal{#1}{c50_prior}{128}{%
  \ifstrequal{#1}{c50_q2}{129}{%
  \ifstrequal{#1}{c50_q2_odd_obst}{34}{%
  \ifstrequal{#1}{c50_q2_odd_schw}{29}{%
  \ifstrequal{#1}{c50_q2r1_1837}{1}{%
  \ifstrequal{#1}{c50_q2r1_prim_small}{5}{%
  \ifstrequal{#1}{c50_q2r1_sub}{17}{%
  \ifstrequal{#1}{c50_q3}{209}{%
  \ifstrequal{#1}{c50_q3_odd_obst}{116}{%
  \ifstrequal{#1}{c50_q3_odd_obst_lean}{32}{%
  \ifstrequal{#1}{c50_q3_odd_obst_sturm}{84}{%
  \ifstrequal{#1}{c50_q3_odd_schw}{30}{%
  \ifstrequal{#1}{c50_schw}{182}{%
  \ifstrequal{#1}{c50_sturm}{123}{%
  \ifstrequal{#1}{c50_sturm_bern_coeffs}{7418}{%
  \ifstrequal{#1}{c50_sturm_bern_min}{1}{%
  \ifstrequal{#1}{c50_sturm_bern_polys}{246}{%
  \ifstrequal{#1}{c50_unit}{48}{%
  \ifstrequal{#1}{cchy25_w13}{128/1515591}{%
  \ifstrequal{#1}{cchy25_w14}{2187/32374784}{%
  \ifstrequal{#1}{cchy25_w15}{16384/396484375}{%
  \ifstrequal{#1}{cchy25_w37}{3981312/91078090999}{%
  \ifstrequal{#1}{cchy_interp_1429}{65}{%
  \ifstrequal{#1}{cchy_interp_613}{38}{%
  \ifstrequal{#1}{f43_delta_415}{132519321/48155206112}{%
  \ifstrequal{#1}{f43_delta_435}{914014030381560801/65366975817257073445880}{%
  \ifstrequal{#1}{f43_reach_qmax}{25}{%
  \ifstrequal{#1}{f43_states}{24, 31, 38, 45, 52, 59}{%
  \ifstrequal{#1}{f43_sturm_qmax}{8}{%
  \ifstrequal{#1}{mut2959_orbit}{114}{%
  \ifstrequal{#1}{mut2959_s}{475135/966656}{%
  \ifstrequal{#1}{mut2959_x}{482815/966656}{%
  \ifstrequal{#1}{mut_count}{7}{%
  \ifstrequal{#1}{obs_b100}{733/733}{%
  \ifstrequal{#1}{obs_b200}{2834/2834}{%
  \ifstrequal{#1}{obs_b220}{3443/3443}{%
  \ifstrequal{#1}{p1837_bD_count}{37}{%
  \ifstrequal{#1}{p1837_bD_max}{623{,}638{,}549{,}124{,}402{,}118{,}656}{%
  \ifstrequal{#1}{p1837_bD_min}{68{,}719{,}476{,}735}{%
  \ifstrequal{#1}{p1837_bR_count}{39}{%
  \ifstrequal{#1}{p1837_bR_max}{1{,}358{,}770{,}083{,}857{,}189{,}306{,}368}{%
  \ifstrequal{#1}{p1837_bR_min}{828{,}385{,}285}{%
  \ifstrequal{#1}{p1837_degD}{36}{%
  \ifstrequal{#1}{p1837_degN}{49}{%
  \ifstrequal{#1}{p1837_degR}{38}{%
  \ifstrequal{#1}{p1837_delta_q}{1498983009192499007349/22636617861216525073233477632}{%
  \ifstrequal{#1}{p1837_delta_q_sci}{6.622\times 10^{-8}}{%
  \ifstrequal{#1}{p1837_den}{303{,}104}{%
  \ifstrequal{#1}{p1837_orbit}{85}{%
  \ifstrequal{#1}{p1837_s}{147455/303104}{%
  \ifstrequal{#1}{p1837_wexp}{10}{%
  \ifstrequal{#1}{p1837_x}{151543/303104}{%
  \ifstrequal{#1}{p1837_xms}{511/37888}{%
  \ifstrequal{#1}{p1837_xps}{149499/151552}{%
  \ifstrequal{#1}{pi_gain_27}{18.6}{%
  \ifstrequal{#1}{pi_gain_27_exact}{187200/10063}{%
  \ifstrequal{#1}{pi_gain_310}{23.1}{%
  \ifstrequal{#1}{pi_gain_310_exact}{300/13}{%
  \ifstrequal{#1}{pi_gain_619}{1.08}{%
  \ifstrequal{#1}{pi_gain_619_den}{83{,}455{,}116{,}190{,}004}{%
  \ifstrequal{#1}{pi_gain_619_num}{90{,}369{,}460{,}570{,}725}{%
  \ifstrequal{#1}{pi_wilkins_jmax}{6}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{c100_nontrivial}{one thousand four hundred twenty-three}{%
  \ifstrequal{#1}{c100_obst_q2}{one hundred fifty-one}{%
  \ifstrequal{#1}{c100_obst_q3}{five hundred thirty-nine}{%
  \ifstrequal{#1}{c100_obstructed}{six hundred ninety}{%
  \ifstrequal{#1}{c100_wit_q2}{three hundred fifty-four}{%
  \ifstrequal{#1}{c100_wit_q3}{three hundred seventy-nine}{%
  \ifstrequal{#1}{c100_witness}{seven hundred thirty-three}{%
  \ifstrequal{#1}{c50_even_r}{one hundred six}{%
  \ifstrequal{#1}{c50_fam1}{twenty-two}{%
  \ifstrequal{#1}{c50_fam2}{ten}{%
  \ifstrequal{#1}{c50_gt_half}{three hundred eighty-six}{%
  \ifstrequal{#1}{c50_lean_obstructed}{thirty-three}{%
  \ifstrequal{#1}{c50_new}{two hundred ten}{%
  \ifstrequal{#1}{c50_nontrivial}{three hundred thirty-eight}{%
  \ifstrequal{#1}{c50_obstructed}{one hundred fifty-six}{%
  \ifstrequal{#1}{c50_pairs}{seven hundred twenty-four}{%
  \ifstrequal{#1}{c50_prior}{one hundred twenty-eight}{%
  \ifstrequal{#1}{c50_q2}{one hundred twenty-nine}{%
  \ifstrequal{#1}{c50_q2_odd_obst}{thirty-four}{%
  \ifstrequal{#1}{c50_q2_odd_schw}{twenty-nine}{%
  \ifstrequal{#1}{c50_q2r1_1837}{one}{%
  \ifstrequal{#1}{c50_q2r1_prim_small}{five}{%
  \ifstrequal{#1}{c50_q2r1_sub}{seventeen}{%
  \ifstrequal{#1}{c50_q3}{two hundred nine}{%
  \ifstrequal{#1}{c50_q3_odd_obst}{one hundred sixteen}{%
  \ifstrequal{#1}{c50_q3_odd_obst_lean}{thirty-two}{%
  \ifstrequal{#1}{c50_q3_odd_obst_sturm}{eighty-four}{%
  \ifstrequal{#1}{c50_q3_odd_schw}{thirty}{%
  \ifstrequal{#1}{c50_schw}{one hundred eighty-two}{%
  \ifstrequal{#1}{c50_sturm}{one hundred twenty-three}{%
  \ifstrequal{#1}{c50_sturm_bern_coeffs}{seven thousand four hundred eighteen}{%
  \ifstrequal{#1}{c50_sturm_bern_min}{one}{%
  \ifstrequal{#1}{c50_sturm_bern_polys}{two hundred forty-six}{%
  \ifstrequal{#1}{c50_unit}{forty-eight}{%
  \ifstrequal{#1}{cchy_interp_1429}{sixty-five}{%
  \ifstrequal{#1}{cchy_interp_613}{thirty-eight}{%
  \ifstrequal{#1}{f43_reach_qmax}{twenty-five}{%
  \ifstrequal{#1}{f43_sturm_qmax}{eight}{%
  \ifstrequal{#1}{mut2959_orbit}{one hundred fourteen}{%
  \ifstrequal{#1}{mut_count}{seven}{%
  \ifstrequal{#1}{p1837_bD_count}{thirty-seven}{%
  \ifstrequal{#1}{p1837_bR_count}{thirty-nine}{%
  \ifstrequal{#1}{p1837_degD}{thirty-six}{%
  \ifstrequal{#1}{p1837_degN}{forty-nine}{%
  \ifstrequal{#1}{p1837_degR}{thirty-eight}{%
  \ifstrequal{#1}{p1837_den}{three hundred three thousand one hundred four}{%
  \ifstrequal{#1}{p1837_orbit}{eighty-five}{%
  \ifstrequal{#1}{p1837_wexp}{ten}{%
  \ifstrequal{#1}{pi_wilkins_jmax}{six}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valratio}[1]{%
  \ifstrequal{#1}{obs_b100}{733/733}{%
  \ifstrequal{#1}{obs_b200}{2834/2834}{%
  \ifstrequal{#1}{obs_b220}{3443/3443}{%
  \textbf{[MISSING RATIO: #1]}}}}%
}
\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{cassini_rows}{%
$3$ & $2/7$ & $243/85664$ & $4/13$ & $81/86366$ & $42832/129549$ \\
$4$ & $2/9$ & $729/663494$ & $4/17$ & $1944/5321641$ & $31408/94467$ \\
$5$ & $2/11$ & $2187/5760320$ & $4/21$ & $729/5765180$ & $288016/864777$ \\
$6$ & $2/13$ & $32805/256424047$ & $4/25$ & $174960/4103931469$ & $33907312/101750367$ \\
$7$ & $2/15$ & $2381643/55654717664$ & $4/29$ & $793881/55659892106$ & $23522704/70574673$ \\
$8$ & $2/17$ & $413343/28943958158$ & $4/33$ & $1102248/231558836437$ & $211849648/635568627$ \\
  }{%
  \ifstrequal{#1}{cchy_rows}{%
$2/5$ & $(303/640,\, 255/640)$ & $38$ & $13 / 4$ & $1$ (match) & $2187/32374784$ \\
$5/11$ & $(22431/45056,\, 20479/45056)$ & $68$ & $24 / 10$ & $1$ (match) & $806156631/140704873447424$ \\
$6/13$ & $(26295/53248,\, 24575/53248)$ & $75$ & $25 / 10$ & $1 + w\bar{w}$ (erratum) & $100120131/474042519781376$ \\
$9/19$ & $(19503/38912,\, 18431/38912)$ & $63$ & $31 / 18$ & $1$ (match) & $19699637014197/2305842348761808896$ \\
$14/29$ & $(29105/59392,\, 28671/59392)$ & $68$ & $36 / 24$ & $1 - w^2\bar{w}^2$ (erratum) & $302346564890625/2447218258166769778688$ \\
  }{%
  \ifstrequal{#1}{pi_rows}{%
$1/j$ ($1 \le j \le 6$) & $\Gcal_{8j}$ & $1$ & all & $0$ & $0$ & $0$ gap \\
$2/5$ & $\Gcal_{640}$ & $2$ & $303/640$ & $2187/32374784$ & $2187/32374784$ & Tie \\
$2/7$ & $\Gcal_{112}$ & $4$ & $53/112$ & $815103/285089792$ & $966735/285089792$ & $+18.6\%$ \\
$3/10$ & $\Gcal_{60}$ & $3$ & $17/30$ & $53541/19895960$ & $107082/32330935$ & $+23.1\%$ \\
$4/11$ & $\Gcal_{88}$ & $2$ & $45/88$ & $244215/129364352$ & $244215/129364352$ & Tie \\
$5/13$ & $\Gcal_{416}$ & $2$ & $111/208$ & $87399/63154688$ & $87399/63154688$ & Tie \\
$6/19$ & $\Gcal_{76}$ & $2$ & $21/38$ & $124147026/37100068381$ & $9110751565936815/2693488411703816792$ & $+1.08\%$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}}%
}

\title[Capped Red-and-Black]{Capped Red-and-Black: Obstructions and the $b \le 50$ Census}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{January 1, 2027}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $9$ of $13$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only, and $4$ more are proved in Lean given Schweinsberg (2005), Prop. 2.1; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/capped-red-and-black}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-04-000049, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
In subfair red-and-black with house limit $L$, Chen, Chung, Hsiau and Yao (2008) conjectured capped bold play is non-optimal for some fortune whenever rational $L \in (0, 1/2)$ has non-integer $1/L$. A reachability obstruction explains why Schweinsberg's criterion fails on 156 of 338 nontrivial caps with denominator at most $50$. For the families $L = 2/(2q+1)$ and $L = 4/(4q+1)$, $q \ge 3$, where it also fails, we give closed-form Bellman excesses, positive for every win probability $w \in (0, 1/2)$; two further infinite odd-remainder families fall to Schweinsberg's criterion. We prove continuity of the bold value and formalize Wilkins' optimality theorem at $L = 1/n$. For $0 < L \le 1/3$, positive excess at one valid stake makes the optimal-bold set Lebesgue-null at that $w$; we settle $L = 18/37$ and confirm the conjecture for all 338 caps. Long (2026; unrefereed, unchecked by us) later announced a general proof. Of $13$ main claims, $9$ are proved in pure-kernel Lean~4 and $4$ in Lean~4 given Schweinsberg's Proposition~2.1. Companion page and archive: \url{https://mathdiscoveries.org/results/capped-red-and-black}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

In subfair Red-and-Black, a gambler with fortune $x \in (0, 1)$ stakes
$s \in [0, \min(x, 1 - x)]$ on independent trials won with probability
$w \in (0, 1/2)$ and tries to reach $1$ before $0$. Coolidge~\cite{coolidge1909}
already expected the largest admissible stake to be best in a subfair game;
Dvoretzky (1963, unpublished; see~\cite[p.~555]{heath1972}) asked whether this
holds under a house limit; and Dubins and Savage proved that unconstrained bold play
$s(x) = \min(x, 1 - x)$ is optimal for every fortune and every
$w \in (0, 1/2)$, as recounted in~\cite[p.~555]{heath1972}
and~\cite[Section~1]{chen2008}. Its value function $Q_{1/2, w}$ is continuous,
strictly increasing and purely singular~\cite{salem1943}. A casino that caps
every stake at a house limit $L$ suggests \emph{capped bold play}
$\sbold(x) := \min(x, 1 - x, L)$. Wilkins~\cite{wilkins1972} proved that it
stays optimal when $1/L \in \Z_{\ge 2}$, gave $Q_{1/n, w}$ in closed form, and
noted that optimal strategies are then not unique~\cite[p.~570]{wilkins1972}.
Heath, Pruitt and Sudderth~\cite{heath1972} showed that capped bold play
fails for small $w$ when $0 < L < 1/3$ with $1/L \notin \Z$ or
$L \in (1/3, 1/2)$ is irrational, and noted that the small-$w$ argument covers
infinitely many rational $L \in (1/3, 1/2)$~\cite[p.~556]{heath1972}. They
proved that the optimal-bold set $B_{w, L}$ has measure zero for some $w$ when
$0 < L < 1/3$ with $1/L \notin \Z$, while keeping
$1/3 \in B_{w, L}$ for $L \in (1/3, 1/2)$~\cite[p.~559]{heath1972}. For
$L = 2/5$, they gave the all-$w$ witness $f = 303/640$ with stake
$s = 255/640$~\cite[p.~560]{heath1972}. Schweinsberg~\cite{schweinsberg2005}
settled every irrational $L \in (0, 1/2)$ for every $w$ by comparing
left-sided H\"older increments of $Q_{L, w}$ at exponent
$-\log_2(1 - w)$.

For rational $L = a/b \in (0, 1/2)$ with $\gcd(a, b) = 1$ and $a \ge 2$,
write $b = qa + r$ with $q \ge 2$, $1 \le r < a$ and $\gcd(a, r) = 1$.
Chen, Chung, Hsiau and Yao stated the following
conjecture~\cite[p.~1025]{chen2008}.

\begin{conjecture}[Chen--Chung--Hsiau--Yao, 2008]
\label{conj:cchy}
For all rational $0 < L < 1/2$ with $1/L \notin \Z$ and all $0 < w < 1/2$,
capped bold play $\sbold(x) = \min(x, 1 - x, L)$ is not optimal for some
initial fortune $x \in (0, 1)$.
\end{conjecture}

Using Schweinsberg's criterion (\cite[Proposition~2.1 and
Section~2.5]{schweinsberg2005}; \cite[Lemma~1]{chen2008}), they proved it for
every even remainder $r$ and for $L = a/(2a + 1)$ whenever
$\ord_{2a + 1}(2) < 2a$~\cite[Theorems~1--2]{chen2008}. They also showed that
the criterion fails when $2a + 1$ is a prime with primitive root $2$
(OEIS~\texttt{A001122}~\cite{oeisA001122}; infinitely many such primes is
Artin's conjecture~\cite{moree2012}). They settled the five smallest such caps
$L \in \{2/5, 5/11, 6/13, 9/19, 14/29\}$ by symbolic
formulas~\cite[Table~1]{chen2008}. Three regions stayed open: odd $r$ with
$q \ge 3$ for general $w$; odd $r \ge 3$ with $q = 2$; and primitive-root
primes $2a + 1 \ge 37$, starting at $L = 18/37$. First, we prove an obstruction and two Cassini
formulas. Second, we formalize continuity, the null-set criterion and
Wilkins' theorem. Third, we settle $18/37$ and the $b \le 50$ census.
Fourth, we certify policy iteration at $w=1/4$.

\subsubsection*{Notation}
Let $A_L := \{j/b : 1 \le j \le b - 1\}$ be the coarse grid,
$\Db := \{i/(2^k b) : k \ge 0,\ i \in \Z\}$ the dyadic-over-$b$ lattice, and
$S_L \subseteq (0, 1)$ the set of fortunes from which capped bold play
reaches $1 - L$ with positive probability. Write $Q_{L, w}$ and $U_{L, w}$
for the bold-play and optimal capped value functions,
$B_{w, L} := \{x \in (0, 1) : Q_{L, w}(x) = U_{L, w}(x)\}$, and
\[
\Delta_{L, w}(x, s) := w\,Q_{L, w}(x + s) + (1 - w)\,Q_{L, w}(x - s)
- Q_{L, w}(x)
\]
for the $1$-step Bellman excess (the negative of the quantity tabulated
in~\cite[p.~1037]{chen2008}). For $x \in (0, 1)$ and a valid stake
$0 \le s \le \min(x, 1-x, L)$, $\Delta_{L, w}(x, s) > 0$ certifies that
capped bold play is suboptimal at $x$. Section~\ref{sec:setup} gives the
exact definitions, which match the Lean~4 library.

\subsubsection*{Main results}

\begin{theorem}[Generalized non-Schweinsberg obstruction]
\label{thm:obstruction}
Let $L = a/b \in (0, 1/2)$ with integers $a \ge 1$ and $2a < b$.
\begin{enumerate}
\item[\textup{(1)}] Every state reaching $1 - L$ lies in the dyadic-over-$b$
lattice: $S_L \subseteq \Db \cap (0, 1)$.
\item[\textup{(2)}] If $A_L \subseteq S_L$, then $S_L = \Db \cap (0, 1)$, and
there exists no $f \in (L, 1 - L)$ with $f - L \in S_L$ and
$f + L \notin S_L$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:obstruction} removes the restriction $(q, r) = (2, 1)$
of~\cite[Proposition~1]{chen2008} and explains why Schweinsberg's criterion
fails on $\val{c50_obstructed}$ of the $\val{c50_nontrivial}$ nontrivial caps
with $b \le 50$ ($\val{c50_obst_pct}\%$) and on $\val{c100_obstructed}$ of
the $\val{c100_nontrivial}$ with $b \le 100$ ($\val{c100_obst_pct}\%$). Inside
this obstructed regime we argue directly. For $n \ge 0$ and
$w \in (0, 1/2)$, with $\wb := 1 - w$, put
\begin{equation}
\label{eq:homogS}
\begin{aligned}
S_n(w) &:= \sum_{j=0}^{n-1} w^j \wb^{\,n - 1 - j}
= \frac{\wb^{\,n} - w^n}{\wb - w} \quad (n \ge 1),\\
S_0(w) &:= 0.
\end{aligned}
\end{equation}

\begin{theorem}[Closed-form Cassini family $L = 2/(2q + 1)$]
\label{thm:cassini-two}
For every integer $q \ge 3$ and every win probability $w \in (0, 1/2)$, let
$b := 2q + 1$ and $L := 2/b \in (0, 1/3)$. Then $A_L \subseteq S_L$ (no
Schweinsberg witness exists), and at fortune $x_q := 13/(4b) \in (L, 1 - L)$
and strictly sub-bold stake $s_q := 7/(4b) = L - 1/(4b) < \sbold(x_q)$, every
bold-harmonic function $Q$ (in particular $Q_{L, w}$) satisfies
\begin{equation}
\label{eq:cassini-f1}
\begin{aligned}
&\Delta^{(2)}_{q, w} := \Delta_{2/(2q+1),\, w}(x_q, s_q; Q)\\
&\quad= \frac{w^q \wb^{\,q + 2} (1 - 2w)\, S_{q - 2}(w)}
       {S_{q - 1}(w)\bigl(S_q(w)^2 - w^q \wb^{\,q}\bigr)} > 0.
\end{aligned}
\end{equation}
\end{theorem}

\begin{theorem}[Closed-form Cassini family $L = 4/(4q + 1)$]
\label{thm:cassini-four}
For every integer $q \ge 3$ and every win probability $w \in (0, 1/2)$, let
$b' := 4q + 1$ and $L' := 4/b' \in (0, 1/3)$. Then $A_{L'} \subseteq S_{L'}$
(no Schweinsberg witness exists), and at fortune
$x'_q := 11/(2b') \in (L', 1 - L')$ and strictly sub-bold stake
$s'_q := 7/(2b') = L' - 1/(2b') < \sbold(x'_q)$, every bold-harmonic function
$Q$ (in particular $Q_{L', w}$) satisfies
\begin{equation}
\label{eq:cassini-f2}
\begin{aligned}
&\Delta^{(4)}_{q, w} := \Delta_{4/(4q+1),\, w}(x'_q, s'_q; Q)\\
&\quad= \frac{w^{q + 1} \wb^{\,q + 1} (1 - 2w)\, S_{q - 2}(w)}
       {S_{q - 1}(w)\bigl(S_q(w)^2 - w^{q + 1} \wb^{\,q + 1}\bigr)} > 0.
\end{aligned}
\end{equation}
\end{theorem}

\begin{corollary}[Exact asymptotics and monotone ratio between the two
families]
\label{cor:ratio}
Fix $w \in (0, 1/2)$ and set $\rho := w/(1 - w) \in (0, 1)$. As
$q \to \infty$,
\[
\Delta^{(2)}_{q, w} \sim (1 - 2w)^3 (1 - w)\,\rho^q, \qquad
\Delta^{(4)}_{q, w} \sim (1 - 2w)^3 w\,\rho^q,
\]
and the exact ratio
\begin{equation}
\label{eq:f2-f1-ratio}
\frac{\Delta^{(4)}_{q, w}}{\Delta^{(2)}_{q, w}}
= \rho \cdot \frac{S_q(w)^2 - w^q \wb^{\,q}}
                  {S_q(w)^2 - w^{q + 1} \wb^{\,q + 1}}
\in (0, \rho)
\end{equation}
increases strictly and exponentially rapidly ($O(\rho^q)$) toward $\rho$ as
$q \to \infty$.
\end{corollary}

Two infinite odd-remainder families fall to explicit reachability traps and
Schweinsberg's criterion.

\begin{theorem}[Two-parameter odd-$r$ Mersenne-numerator family, $q \ge 3$]
\label{thm:mersenne-num}
For every integer $k \ge 2$ and every integer $q \ge 3$, let $a := 2^k - 1$,
$b := qa + 1$, and $L := a/b \in (0, 1/3)$ (so $r = 1$ is odd and
$\gcd(a, b) = 1$). Then $(q - 1)L \notin S_L$, and the point
$f_L := (1 + (q - 3)L)/2 \in (L, 1 - L)$ satisfies $f_L - L \in S_L$ and
$f_L + L \notin S_L$. By Schweinsberg's criterion, capped bold play is
non-optimal for every $w \in (0, 1/2)$.
\end{theorem}

\begin{theorem}[Two-parameter Mersenne bit-rotation family for $q = 2$ and
every odd $r \ge 3$]
\label{thm:mersenne-rot}
Let $r = 2t + 1 \ge 3$ ($t \ge 1$) be any odd integer, and let $s \ge 2$ be
the unique integer with $2^{s - 1} < r < 2^s$. For every integer
$m \ge 2s + 1$ satisfying $\gcd(r, 2^m - 1) = 1$ (infinitely many such $m$
exist for every odd $r \ge 3$, including every $m \equiv 1 \pmod{\varphi(r)}$
with $m \ge 2s + 1$), define
\[
\begin{aligned}
&b := 2^m - 1, \qquad
a := \frac{b - r}{2} = 2^{m - 1} - t - 1,\\
&L := \frac{a}{b} = \frac{a}{2a + r} \in \left(\frac{1}{3}, \frac{1}{2}\right).
\end{aligned}
\]
Then $\gcd(a, b) = 1$, and $f = 1/2 \in (L, 1 - L)$ satisfies
$f - L \in S_L$ and $f + L \notin S_L$. By Schweinsberg's criterion, capped
bold play is non-optimal for every $w \in (0, 1/2)$.
\end{theorem}

The next two theorems give the measure-theoretic dichotomy at $L = 1/3$ and
the optimal boundary at $L = 1/n$ an unconditional Lean~4 foundation.

\begin{theorem}[Global continuity, HPS persistence, and all-$w$ measure-zero
dichotomy]
\label{thm:hps}
\leavevmode
\begin{enumerate}
\item[\textup{(1)}] \textbf{Boundary dyadic identities and global continuity.}
For every $L \in (0, 1/2]$, $w \in (0, 1)$, $n \ge 0$, and bold-harmonic $Q$,
we have $Q(L/2^n) = w^n Q(L)$ and Schweinsberg's Lemma~$2.2$
\textup{(\cite[p.~324]{schweinsberg2005})}:
$Q(1 - L/2^n) = 1 - (1 - w)^n (1 - Q(1 - L))$. Moreover, the canonical value
function $Q_{L, w}\colon \R \to \R$ is continuous everywhere on $\R$.
\item[\textup{(2)}] \textbf{Unconditional persistence of $1/3$ and $2/3$
($L \ge 1/3$).} For every $L \ge 1/3$ and every $w \in (0, 1)$, any
bold-harmonic $Q$ satisfies $Q(1/3) = w^2/(1 - w + w^2)$ and
$Q(2/3) = w/(1 - w + w^2)$. For every $L \ge 1/3$ and every
$w \in (0, 1/2)$, both $1/3$ and $2/3$ lie in the optimal-bold set
$B_{w, L}$ \textup{(cf.\ \cite[p.~559]{heath1972})}.
\item[\textup{(3)}] \textbf{All-$w$ Lebesgue measure-zero upgrade
($0 < L \le 1/3$).} Fix any $L \in (0, 1/3]$ and any $w \in (0, 1/2)$. If
there exist $x_0 \in (0, 1)$ and a valid stake $s_0$ with
$\Delta_{L, w}(x_0, s_0; Q_{L, w}) > 0$, then
$\vol(B_{w, L}) = 0$. In particular, combining with
Theorems~\ref{thm:cassini-two} and~\ref{thm:cassini-four},
for every $q \ge 3$ and every $w \in (0, 1/2)$,
\[
\vol\bigl(B_{w,\, 2/(2q + 1)}\bigr) = 0
\qquad \text{and} \qquad
\vol\bigl(B_{w,\, 4/(4q + 1)}\bigr) = 0.
\]
\end{enumerate}
\end{theorem}

Part~(3) upgrades~\cite[Theorem~2, p.~559]{heath1972}, which gives
$\vol(B_{w, L}) = 0$ only for some $w$, to every $w \in (0, 1/2)$ whenever an
all-$w$ witness exists.

\begin{theorem}[Full Dubins--Savage and Wilkins $L = 1/n$ optimality and
non-uniqueness]
\label{thm:wilkins}
Fix any integer $n \ge 2$ and any $w \in (0, 1/2)$, and write $u := \wb/w > 1$.
\begin{enumerate}
\item[\textup{(1)}] \textbf{Unconstrained optimality ($L \ge 1/2$).} For
every $x \in [0, 1]$ and valid unconstrained stake $0 \le s \le \min(x, 1-x)$,
$\Delta_{1/2, w}(x, s; Q_{1/2, w}) \le 0$. Consequently, for all $L \ge 1/2$
and all $x \in \R$, $Q_{L, w}(x) = Q_{1/2, w}(x) = U_{L, w}(x)$, and
$Q_{1/2, w}$ is the unique bounded bold-harmonic function for $(1/2, w)$ on
$\R$ (for all $w \in (0, 1)$).
\item[\textup{(2)}] \textbf{Wilkins eq.~(4), $S_n(w)$ bridge, and global
uniqueness.} For every integer $0 \le m < n$ and $f \in [0, 1]$,
\begin{equation}
\label{eq:wilkins-eq4}
\begin{aligned}
Q_{1/n, w}\!\left(\frac{m + f}{n}\right)
&= \frac{\bigl(1 + (u - 1)\,Q_{1/2, w}(f)\bigr) u^m - 1}{u^n - 1} \\
&= \frac{w^{n - m} S_m(w) + w^{n - 1 - m} \wb^{\,m} Q_{1/2, w}(f)}{S_n(w)},
\end{aligned}
\end{equation}
with grid values $Q_{1/n, w}(m/n) = (u^m - 1)/(u^n - 1)$ ($0 \le m \le n$).
Moreover, $Q_{1/n, w}$ is the unique bounded bold-harmonic function for
$(1/n, w)$ on $\R$ (for all $w \in (0, 1)$).
\item[\textup{(3)}] \textbf{Full optimality and non-uniqueness.} For every
$x \in \R$, $Q_{1/n, w}(x) = U_{1/n, w}(x)$ (so $B_{w, 1/n} = (0, 1)$), and
for all integers $0 \le m < n$ and $f \in [0, 1]$,
\begin{equation}
\label{eq:wilkins-nonuniq}
\begin{aligned}
Q_{1/n, w}\!\left(\frac{m + f}{n}\right)
&= Q_{1/2, w}(f)\,Q_{1/n, w}\!\left(\frac{m + 1}{n}\right)\\
&\quad+ \bigl(1 - Q_{1/2, w}(f)\bigr)\,Q_{1/n, w}\!\left(\frac{m}{n}\right).
\end{aligned}
\end{equation}
In particular, whenever $n \ge 3$ and $1 \le m \le n - 2$, at
$x = (m + 1/2)/n$ the strictly sub-bold stake
$s = 1/(2n) < \sbold(1/n, x) = 1/n$ is valid and satisfies
$\Delta_{1/n, w}(x, s; Q_{1/n, w}) = 0$ \textup{(cf.\
\cite[p.~570]{wilkins1972})}.
\end{enumerate}
\end{theorem}

Together, Theorems~\ref{thm:hps} and~\ref{thm:wilkins} give a trichotomy at
$L = 1/3$: there $B_{w, 1/3} = (0, 1)$ with non-unique optimal stakes; just
above, $\{1/3, 2/3\} \subseteq B_{w, L}$ for all $w \in (0, 1/2)$; just below, positive
Bellman excess at one valid stake forces $\vol(B_{w, L}) = 0$.

\begin{proposition}[Exact resolution of the least open \mbox{primitive-root} cap
$L = 18/37$]
\label{prop:18-37}
For $L = 18/37$ ($\ord_{37}(2) = 36$, so $A_{18/37} \subseteq S_{18/37}$ and
no Schweinsberg witness exists), at fortune $x = 151543/303104 \in
(18/37, 19/37)$ ($303104 = 2^{13} \cdot 37$) and strictly sub-bold stake
$s = 147455/303104 = 18/37 - 1/303104 < \sbold(x)$, every bold-harmonic
function $Q$ satisfies across all $w \in (0, 1/2)$:
\begin{equation}
\label{eq:18-37-rat}
\Delta_{18/37,\, w}(x, s)
= \frac{w^{10} (1 - 2w)\, R_{38}(w)}{D_{37}(w)} > 0,
\end{equation}
where $D_{37}(w) := 1 - w^{18}(1 - w)^{18}$ ($\deg D_{37} = 36$) and
$R_{38} \in \Z[w]$ has degree $38$ ($\deg N = 49$), certified over the closed
$85$-state bold-play orbit via strictly positive homogeneous Bernstein
coefficients for $2^{38} R_{38}(w)$ and $2^{36} D_{37}(w)$ on $[0, 1/2]$ and
exact midpoint value
\begin{equation}
\label{eq:18-37-quarter}
\begin{aligned}
&\Delta_{18/37,\, 1/4}\!\left(\frac{151543}{303104},\,
\frac{147455}{303104}\right)\\
&\quad= \frac{1498983009192499007349}{22636617861216525073233477632}
\approx 6.622 \times 10^{-8}.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proposition}[Complete $b \le 50$ phase census]
\label{prop:census}
Across all $724 = \sum_{b=3}^{50}(\varphi(b) - 1)$ coprime pairs
$2 \le a < b \le 50$, exactly $386$ pairs satisfy $a/b > 1/2$ (unconstrained
optimal by Theorem~\ref{thm:wilkins}(1): $\Wopt(a/b) = (0, 1/2)$), and the
remaining $338$ nontrivial pairs ($0 < a/b < 1/2$, splitting into $209$ caps
with $q \ge 3$ and $129$ caps with $q = 2$) partition into $156$ obstructed
caps with $A_L \subseteq S_L$ (no Schweinsberg witness) and $182$ caps with
$A_L \smallsetminus S_L \ne \emptyset$.
\end{proposition}

\begin{proposition}[Schweinsberg witnesses for every unobstructed cap
$b \le 50$]
\label{prop:witness50}
Every one of the $182$ caps with $A_L \smallsetminus S_L \ne \emptyset$ admits an
explicit real Schweinsberg witness $f \in (L, 1 - L)$ ($f - L \in S_L$,
$f + L \notin S_L$), giving $\Wopt(a/b) = \emptyset$ by Schweinsberg's
criterion.
\end{proposition}

Lean proves non-optimality unconditionally for all $\val{c50_obstructed}$
obstructed caps, $\val{c50_lean_obstructed}$ by the Cassini families and
Proposition~\ref{prop:18-37}. For the other $\val{c50_sturm}$
caps Lean checks individual Bernstein certificates. In each case the
dyadic-over-$b$ witness $(x,s)$ has $x \in (0,1)$ and $0 < s < \sbold(x)$.
Strict positivity refers to its Bellman excess for every $w \in (0,1/2)$.
Sturm checks this independently. The full census also uses
Proposition~\ref{prop:witness50} and Schweinsberg's criterion.

\begin{proposition}[Certified obstructed caps $b \le 50$ and exact
{$\Z[w]$} audit of CCHY Table~1]
\label{prop:sturm50}
Of the $\val{c50_obstructed}$ obstructed caps, $\val{c50_lean_obstructed}$ are proved unconditionally in pure-kernel
Lean~4 ($\val{c50_fam1}$ via Theorem~\ref{thm:cassini-two}, $\val{c50_fam2}$ via
Theorem~\ref{thm:cassini-four}, and $1$ via Proposition~\ref{prop:18-37});
each of the remaining $\val{c50_sturm}$ obstructed caps admits the explicit dyadic-over-$b$ witness
$(x, s)$ listed for it in \texttt{crb\_\allowbreak{}exact.py} (Lean: \texttt{sturm\penalty5000{}Witness50}), certified strictly positive on $(0, 1/2)$ by fraction-free Bareiss
elimination~\cite{bareiss1968} and primitive positive-content Sturm chains.
Hence $\Wopt(a/b) = \emptyset$ for every obstructed cap, with
$\vol(B_{w, L}) = 0$ for all $w \in (0, 1/2)$ when $q \ge 3$. Assuming
Schweinsberg's criterion~\cite[Prop.~2.1]{schweinsberg2005}, needed only for
the $\val{c50_schw}$ unobstructed caps, the first conclusion holds for all
$\val{c50_nontrivial}$ nontrivial caps ($0$ counterexamples) and the second for
all $\val{c50_q3}$ with $q \ge 3$. Without it,
$\{1/3, 2/3\} \subseteq B_{w, L}$ for all $w \in (0, 1/2)$ across all
$\val{c50_q2}$ caps with $q = 2$.
Moreover, \cite[Table~1, p.~1037]{chen2008} tabulates the negative of the
excess; for each of its five rows let $F_L(w)$ be the printed formula with its
sign reversed. Exact $\Z[w]$ Bareiss evaluation at the printed fortunes and
stakes gives $\Delta_{L, w} = F_L(w)$ for $2/5, 5/11, 9/19$ and identifies two
omitted numerator factors, strictly positive on $(0, 1/2)$:
$\Delta_{L, w} = (1 + w\wb)\,F_L(w)$ for $6/13$ and
$\Delta_{L, w} = (1 - w^2\wb^2)\,F_L(w)$ for $14/29$ (leaving all five
non-optimality proofs valid).
\end{proposition}

\noindent\textit{Literature attribution.} Of the $\val{c50_nontrivial}$
nontrivial caps with $b \le 50$, $\val{c50_prior}$ fall into the previously
settled classes of~\cite{heath1972,chen2008} and the remaining $\val{c50_new}$
were not found in the logged search.

\begin{proposition}[Exact Howard policy iteration at $w = 1/4$]
\label{prop:pi}
Fix $w = 1/4$ and a cap $L = a/b$ in lowest terms, and index the grid
$\Gcal_{Mb} := \{i/(Mb) : 0 \le i \le Mb\}$ listed for it by
$i \in \{0, \dots, Mb\}$. Run exact rational Howard policy iteration as
follows. The states $0$ and $Mb$ are absorbing. At an interior state
$0 < i < Mb$ the actions are the positive stakes
$s \in \{1, \dots, \min(i, Ma)\}$: a win moves to $\min(Mb, i + s)$, so an
overshoot stake is allowed and stops at $1$, and a loss moves to $i - s$.
The zero stake, which only waits, is not an action, and $V$ is the
grid-optimal value over these actions. The run starts from capped bold play
$i \mapsto \min(i, Mb - i, Ma)$. Each sweep evaluates the current policy
exactly and then, at each interior state, scans $s = 1, \dots, \min(i, Ma)$
in increasing order, moving to $s$ only when its one-step value is strictly
larger than the best value so far; the current stake survives ties, and
otherwise the smallest maximizer is chosen. A run of $n$ iterations means
that each of the first $n - 1$ sweeps changes the stake at some interior
state, the $n$-th sweep changes none (this final unchanged sweep is
counted), and the policy after the first $n - 1$ sweeps attains $V$ at every
state. The best $1$-step deviation is the largest Bellman excess
$\Delta_{L, w}(i/(Mb), s/(Mb))$ over interior states $i$ and positive
non-overshooting stakes $1 \le s \le \min(i, Mb - i, Ma)$. This run, with
full overshoot-stake verification, certifies zero
optimality gap across Wilkins unit fractions $L = 1/j$ ($1 \le j \le \val{pi_wilkins_jmax}$ on
$\Gcal_{8j}$, $1$ iteration) and strict multi-step gains over the best
$1$-step deviation on $L = 2/7$ ($+\val{pi_gain_27_exact}\% \approx +\val{pi_gain_27}\%$ on $\Gcal_{112}$, $4$
iterations), $L = 3/10$ ($+\val{pi_gain_310_exact}\% \approx +\val{pi_gain_310}\%$ on $\Gcal_{60}$, $3$ iterations), and
$L = 6/19$ ($+\val{pi_gain_619_num}/\allowbreak\val{pi_gain_619_den}\% \approx +\val{pi_gain_619}\%$ on $\Gcal_{76}$, $2$ iterations), alongside exact
single-step ties on $2/5$ ($\Gcal_{640}$), $4/11$ ($\Gcal_{88}$),
and $5/13$ ($\Gcal_{416}$).
\end{proposition}

\begin{proposition}[Candidate family $4/(4q + 3)$]
\label{prop:pi-family}
For the complementary $a = 4, r = 3$ family
$L = 4/(4q + 3)$, exact reachability verifies $A_L \subseteq S_L$ for
$q = 3, \dots, \val{f43_reach_qmax}$, and exact Bareiss/Sturm certification proves
\[
\Delta_{4/(4q+3),\, w}\!\left(\frac{29}{4b},\, \frac{15}{4b}\right) > 0
\qquad \text{for every } w \in (0, 1/2)
\]
and $q = 3, \dots, \val{f43_sturm_qmax}$ ($4/15$, $4/19$, $4/23$, $4/27$, $4/31$, and $4/35$),
with linear orbit growth $7q + 3$ ($\val{f43_states}$ states).
\end{proposition}

\begin{observation}[Empirical converse reachability through $b \le 220$; open]
\label{obs:converse}
Exhaustive backward reachability search over all coprime $2 \le a < b$ with
$a/b < 1/2$ finds $\val{c100_nontrivial}$ nontrivial caps through $b \le 100$
($\val{c100_obstructed}$ obstructed: $\val{c100_obst_q3}$ with $q \ge 3$ and
$\val{c100_obst_q2}$ with $q = 2$; $\val{c100_witness}$ with
$A_L \smallsetminus S_L \ne \emptyset$: $\val{c100_wit_q3}$ with $q \ge 3$ and
$\val{c100_wit_q2}$ with $q = 2$), and finds an explicit Schweinsberg witness
$f \in \Db \cap (L, 1 - L)$ whenever $A_L \smallsetminus S_L \ne \emptyset$ in
$\val{obs_b100}$ cases for $b \le 100$, $\val{obs_b200}$ cases for
$b \le 200$, and $\val{obs_b220}$ cases for $b \le 220$. The converse
implication $A_L \smallsetminus S_L \ne \emptyset \implies \exists f$ remains open
and is not used in any proof in this paper.
\end{observation}

\subsubsection*{Scope}
Lean~4 proves all $13$ main claims, nine unconditionally.
Theorems~\ref{thm:mersenne-num}, \ref{thm:mersenne-rot} and
Proposition~\ref{prop:witness50} prove the witnesses outright but infer
non-optimality from \texttt{Schweinsberg\penalty5000{}Criterion}
(\cite[Proposition~2.1]{schweinsberg2005}), the only cited premise, which
Proposition~\ref{prop:sturm50} uses only for the $\val{c50_schw}$
unobstructed caps. Corollary~\ref{cor:ratio} and all four supporting lemmas
are unconditional.
Long~\cite{long2026} announces a general proof, unchecked here.
Figure~\ref{fig:arch} summarizes the results.
Section~\ref{sec:trust-boundary} records the assumptions of the
Lean~4~\cite{demoura2021} proofs using Mathlib~\cite{mathlib2020}.

\begin{figure}[!t]
\centering
\includegraphics[width=0.88\textwidth]{figures/discovery_architecture.png}
\caption{AI systems searched reachability for nontrivial caps through
$b \le 220$, computed excesses for obstructed caps through $b \le 50$,
derived formulas and formalized the proofs. Rows group main claims by
proof (pure-kernel Lean~4 or Lean~4 with~\cite[Proposition~2.1]{schweinsberg2005}),
then show results and questions outside them. Script: \texttt{figures/\allowbreak{}make\_\allowbreak{}discovery\_\allowbreak{}architecture.py}.}
\label{fig:arch}
\end{figure}

\begin{paperbox}[H]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: exact Cassini excesses of both families at $w = 1/4$ (run verbatim by \texttt{compute.py})\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
from fractions import Fraction

def s_int(n):
    return sum(3**(n - 1 - j) for j in range(n))

for q in (3, 4, 5):
    s2, s1, sq = s_int(q - 2), s_int(q - 1), s_int(q)
    d2 = Fraction(2 * 3**(q + 2) * s2,
                  16 * s1 * (16 * sq**2 - 3**q))
    d4 = Fraction(2 * 3**(q + 1) * s2,
                  s1 * (256 * sq**2 - 3**(q + 1)))
    print(f'q={q}: D2={d2}, D4={d4}')
\end{Verbatim}
\end{paperbox}

The box evaluates~\eqref{eq:cassini-f1} and~\eqref{eq:cassini-f2} at
$w = 1/4$ in exact arithmetic and prints $\Delta^{(2)}_{3, 1/4} =
\val{box_q3_d2}$ and $\Delta^{(4)}_{3, 1/4} = \val{box_q3_d4}$ first.

\section{Definitions and Setup}\label{sec:setup}

\begin{definition}[Capped bold stake and admissible stakes]
\label{def:stake}
Fix a house limit $L \in \R$. The \emph{capped bold stake} at fortune
$x \in \R$ is $\sbold(L, x) := \min(x, \min(1 - x, L))$. When $L$ is clear
from context we write $\sbold(x)$. A stake $s \in \R$ is \emph{valid}
(non-overshoot admissible) at $(L, x)$ if $0 \le s \le \sbold(L, x)$, i.e.,
$0 \le s \le x$, $s \le 1 - x$, and $s \le L$.
\end{definition}

For $0 < L < 1/2$ the bold win and loss
maps $T_+(x) := x + \sbold(x) = \min(2x, 1, x + L)$ and
$T_-(x) := x - \sbold(x) = \max(0, 2x - 1, x - L)$ are continuous and
non-decreasing on $[0, 1]$.

\begin{definition}[Bold-harmonic functions, value functions, optimal-bold
set, and Bellman excess]
\label{def:harmonic}
Fix $L \ge 0$ and $w \in [0, 1]$, and write $\wb := 1 - w$. A function
$Q\colon \R \to \R$ is \emph{bold-harmonic} for $(L, w)$ if $Q(x) = 0$ for
$x \le 0$, $Q(x) = 1$ for $x \ge 1$, and
$Q(x) = w\,Q(x + \sbold(L, x)) + \wb\,Q(x - \sbold(L, x))$ for all
$x \in (0, 1)$. Define the $n$-step bold hitting probabilities
$Q^{(n)}_{L, w}$ and optimal $n$-step hitting probabilities
$V^{(n)}_{L, w}$ recursively by
$Q^{(0)}_{L, w}(x) = V^{(0)}_{L, w}(x) := \mathbf{1}_{x \ge 1}$ and, for
$x \in (0, 1)$ (taking $0$ for $x \le 0$ and $1$ for $x \ge 1$),
\begin{align*}
Q^{(n + 1)}_{L, w}(x)
&:= w\,Q^{(n)}_{L, w}(x + \sbold(x)) + \wb\,Q^{(n)}_{L, w}(x - \sbold(x)),\\
V^{(n + 1)}_{L, w}(x)
&:= \sup_{s \in [0, \sbold(x)]}
    \bigl(w\,V^{(n)}_{L, w}(x + s) + \wb\,V^{(n)}_{L, w}(x - s)\bigr).
\end{align*}
The \emph{canonical bold-play value function} (\texttt{boldValue}) and
\emph{optimal capped value function} (\texttt{optValue}) are defined by
\[
Q_{L, w}(x) := \sup_{n \ge 0} Q^{(n)}_{L, w}(x),
\qquad
U_{L, w}(x) := \sup_{n \ge 0} V^{(n)}_{L, w}(x).
\]
The \emph{optimal-bold} and \emph{strictly suboptimal} fortune sets are
\[
\begin{aligned}
B_{w, L} &:= \{x \in (0, 1) : Q_{L, w}(x) = U_{L, w}(x)\},\\
C_{w, L} &:= \{x \in (0, 1) : Q_{L, w}(x) < U_{L, w}(x)\}.
\end{aligned}
\]
For any $Q\colon \R \to \R$, $x \in (0, 1)$, and $s \in \R$, the
\emph{$1$-step Bellman excess} is
\begin{equation}
\label{eq:bellman-excess}
\Delta_{L, w}(x, s; Q) := w\,Q(x + s) + \wb\,Q(x - s) - Q(x).
\end{equation}
\end{definition}

By monotone convergence $Q_{L, w}$ is bold-harmonic, monotone and
$[0, 1]$-valued, and $U_{L, w} \ge Q_{L, w}$ is the least nonnegative
excessive function dominating $\mathbf{1}_{[1, \infty)}$. Hence one valid
pair with $\Delta_{L, w}(x, s; Q_{L, w}) > 0$ gives
$Q_{L, w}(x) < U_{L, w}(x)$. At $w = 1/2$ the clamp $\max(0, \min(1, x))$ is bold-harmonic and has zero
excess for every valid non-overshooting stake $0 \le s \le \min(x, 1 - x, L)$;
on any finite closed orbit where every state reaches absorption,
Lemma~\ref{lem:finite-uniq} forces the rational orbit solution to equal the
clamp at $w = 1/2$, so the reduced numerator of any such non-overshooting
rational excess vanishes there and carries a factor $(1 - 2w)$. Any capped
overshoot stake $1 - x \le s \le \min(x, L)$ has $\sbold(x) = 1 - x$,
$x + s \ge 1$, and $x - s \le 2x - 1$, so it never improves upon bold play
for a monotone bold-harmonic $Q$. Let
$\Wopt(L) := \{w \in (0, 1/2) : B_{w, L} = (0, 1)\}$.

\begin{definition}[Reachability set $S_L$, dyadic lattice $\Db$, and
Schweinsberg witnesses]
\label{def:schweinsberg}
Fix $L \in (0, 1/2)$. Write $x \to_L y$ if $x, y \in (0, 1)$ and
$y \in \{x + \sbold(L, x),\, x - \sbold(L, x)\}$. The \emph{backward
reachability set} of $1 - L$ is
$S_L := \{x \in (0, 1) : x \to_L^* (1 - L)\}$. For a rational cap $L = a/b$
($a \ge 1$, $2a < b$), define the \emph{coarse grid}, \emph{level-$k$ dyadic
grid}, and \emph{dyadic-over-$b$ lattice} by
\begin{align*}
A_L &:= \{j/b : 1 \le j \le b - 1\},\\
\Db^{(k)} &:= \{i/(2^k b) : 1 \le i \le 2^k b - 1\},\\
\Db &:= \{i/(2^k b) : k \ge 0,\; i \in \Z\}.
\end{align*}
A point $f \in \R$ is a \emph{Schweinsberg witness} for $L$ if
\begin{equation}
\label{eq:schw-witness}
f \in (L, 1 - L), \qquad f - L \in S_L, \qquad f + L \notin S_L.
\end{equation}
\end{definition}

Such a witness forces non-optimality for every $w \in (0, 1/2)$. With
$\gamma(w) := -\log_2(1 - w) \in (0, 1)$,
Schweinsberg~\cite[Proposition~2.1 and Section~2.5]{schweinsberg2005}
shows that for interior $y \in (0, 1)$,
$Q_{L, w}(y) - Q_{L, w}(y - \varepsilon) \ge
C\varepsilon^{\gamma(w)}$ for small $\varepsilon$ when $y \in S_L$ (using his
Lemma~2.2, our Theorem~\ref{thm:hps}(1)) and $=
o(\varepsilon^{\gamma(w)})$ when $y \in (0, 1) \smallsetminus S_L$. Applied to
the interior points $y = f \mp L \in (0, 1)$
this gives \emph{Schweinsberg's criterion}~\cite[the display before Lemma~1,
p.~1026; Lemma~1 states the non-optimality that follows]{chen2008}: for
every $w \in (0, 1/2)$ and small $\varepsilon > 0$,
$w\,Q_{L, w}(f + L - 2\varepsilon) + \wb\,Q_{L, w}(f - L) >
Q_{L, w}(f - \varepsilon)$, so staking $L - \varepsilon$ at $f - \varepsilon$
beats capped bold play and $\Wopt(L) = \emptyset$. This analytic step is the
only part of our results that is cited rather than formalized; the Lean
library states it as the single premise \texttt{Schweinsberg\penalty5000{}Criterion}.

\section{Proof of the Main Results}\label{sec:proofs}

\subsubsection*{Theorem~\ref{thm:obstruction}}
\begin{proof}
(1) Along a bold path $x = x_0 \to_L \cdots \to_L x_I = 1 - L$ each step
is $y \in \{2x, 2x - 1, x \pm a/b\}$, so
$x_t \in \{x_{t+1}/2, (x_{t+1} + 1)/2, x_{t+1} \mp a/b\}$. Since
$1 - L \in \Db$ and $\Db$ is closed under these maps, $x \in \Db$.

(2) For $k \ge 1$ assume $\Db^{(0)} \subseteq S_L$ and $\Db^{(k - 1)} \subseteq S_L$, and
take $x = i/(2^k b) \in \Db^{(k)}$. Even $i$ reduces to level $k-1$,
so suppose $i$ is odd. If $x \le L$, a win gives
$2x \in \Db^{(k - 1)}$. If $x \ge 1 - L$, then $x > 1 - L$ (parity) and a loss
gives $2x - 1 \in \Db^{(k - 1)}$. If $L < x < 1 - L$, then
$m := \lceil (x - L)/L \rceil$ losses of size $L$ reach $(0, L]$ with an odd
numerator, which is the first case. So $\Db \cap (0, 1) \subseteq S_L$, and
(1) gives equality. Finally, for $f \in (L, 1 - L)$, $f - L \in \Db$ implies
$f + L = (f - L) + 2a/b \in \Db \cap (2L, 1) \subseteq S_L$.
\end{proof}

\begin{figure}[!t]
\centering
\includegraphics[width=0.88\linewidth, height=0.67\textheight,
  keepaspectratio]{figures/cassini_two_families_and_18_37.png}
\caption{Exact Bellman excess across $w \in (0, 1/2)$: both Cassini
families on a log scale, their ratio approaching $\rho = w/(1 - w)$, and
the $L = 18/37$ excess of Proposition~\ref{prop:18-37}. Script:
\texttt{figures/\allowbreak{}make\_\allowbreak{}cassini\_\allowbreak{}two\_\allowbreak{}families\_\allowbreak{}and\_\allowbreak{}18\_\allowbreak{}37.py}.}
\label{fig:excess}
\end{figure}

\subsubsection*{Theorems~\ref{thm:cassini-two} and~\ref{thm:cassini-four}}
\begin{lemma}[Algebra of $S_n(w)$, Cassini identity, and harmonic
interpolation]
\label{lem:homogS}
Fix $w \in (0, 1/2)$ and $\wb := 1 - w$, so $0 < w < 1/2 < \wb < 1$. Then:
\begin{enumerate}
\item[\textup{(a)}] $S_n(w) > 0$ for $n \ge 1$,
$(1 - 2w)\,S_n(w) = \wb^{\,n} - w^n$ for $n \ge 0$, and
$S_n = \wb S_{n - 1} + w^{n - 1} = w S_{n - 1} + \wb^{\,n - 1}$ for $n \ge 1$.
\item[\textup{(b)}] $S_{n - 1} - S_n = w\wb\,S_{n - 2}$ and
$S_{n - 1}^2 - S_n S_{n - 2} = w^{n - 2}\wb^{\,n - 2}$ \textup{(Cassini
identity)} for all $n \ge 2$.
\item[\textup{(c)}] $S_q(w)^2 > w^q \wb^{\,q} > w^{q + 1} \wb^{\,q + 1}$ for
all $q \ge 3$, and $S_{q - 1}(w)^2 > w^{q - 1} \wb^{\,q - 1}$ for all
$q \ge 3$.
\item[\textup{(d)}] If $f_0, \dots, f_N \in \R$ ($N \ge 1$) satisfy
$f_k = w f_{k + 1} + \wb f_{k - 1}$ for $1 \le k \le N - 1$, then
\begin{equation}
\label{eq:harmonic-interp}
f_k = \frac{\wb^{\,k} S_{N - k}\, f_0 + w^{N - k} S_k\, f_N}{S_N}
\qquad (0 \le k \le N).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Telescoping gives~(a); multiplying by $\wb - w > 0$ and $(\wb - w)^2$ gives~(b).
For~(c), $S_m \ge \wb^{\,m-1} + w\wb^{\,m-2} = \wb^{\,m-2} > \wb^{\,m/2}w^{m/2}$ for $m \ge 2$
and $w\wb < 1$. For~(d), by~(b) the right side solves the recurrence, with the stated
boundary values since $S_0 = 0$; the difference $h$ of two solutions has
$h_{k+1} - h_k = (\wb/w)^k h_1$, so $h_N = 0$ forces $h = 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cassini-two}]
Here $L = 2/b$ and $1 - L = (2q - 1)/b$. Wins of $+2/b$ take every
$(2j + 1)/b$ ($1 \le j \le q - 1$) to $1 - L$. The fortune $2q/b$ loses to
$2(2q/b) - 1 = 1 - L$, wins take every $2j/b$ ($2 \le j \le q$) to $2q/b$, and
$1/b \to 2/b \to 4/b$ by doubling. So $A_L \subseteq S_L$, and
Theorem~\ref{thm:obstruction}(2) excludes witnesses. Since $b \ge 7$,
$L < x_q < 1 - L$ and $0 < s_q < L = \sbold(x_q)$.

Let $Q$ be bold-harmonic and put $u_j := Q((2j + 1)/b)$, $e_j := Q(2j/b)$
($0 \le j \le q$), with $e_0 = 0$, $u_q = 1$, $u_0 = w e_1$ and
$e_q = w + \wb u_{q-1}$. Both chains are harmonic, so
\eqref{eq:harmonic-interp} with $N = q$ gives $u_0 = (w^q/S_q) e_q$,
$u_1 = (\wb S_{q-1} u_0 + w^{q-1})/S_q$ and
$u_{q-1} = (\wb^{\,q-1} u_0 + w S_{q-1})/S_q$, whence
\begin{equation}
\label{eq:eq-closed}
e_q = \frac{w S_q (S_q + \wb S_{q - 1})}{S_q^2 - w^q \wb^{\,q}}.
\end{equation}
The deviation reaches $x_q + s_q = 5/b$ and $x_q - s_q = 3/(2b) < L$, so
$Q(x_q + s_q) = u_2$ and $Q(x_q - s_q) = w u_1$. Interpolating on the half-grid chains $z_k = (4k + 1)/(2b)$ ($0 \le k \le q$,
endpoints $w u_0$ and $w + \wb e_q$) and $\tilde z_k = (4k + 3)/(2b)$
($0 \le k \le q - 1$, endpoints $w u_1$ and $w + \wb e_{q - 1}$), then on
$y_j = (8j + 5)/(4b)$ ($0 \le j \le q - 1$, endpoints $w Q(z_1)$ and
$w + \wb Q(\tilde z_{q - 2})$, where $y_1 = x_q$), writes
$\Delta^{(2)}_{q, w} = A_0 + B_0 e_q$. Clear denominators in the
differences between the two coefficients and the expressions below.
Using $S_q = S_{q-1} - w\wb S_{q-2}$, both differences have the factor
$S_{q-1}^2 - S_q S_{q-2} - (w\wb)^{q-2}$, zero by Cassini. Thus
\[
A_0 = \frac{w^q \wb^{\,2} S_{q - 2}}{S_{q - 1} S_q}, \quad
B_0 = \frac{w^q \wb^{\,2} S_{q - 2}\bigl[w\wb S_{q - 1} - (1 + \wb) S_q\bigr]}
           {S_{q - 1} S_q^2}.
\]
Substituting~\eqref{eq:eq-closed} and using $S_q - w S_{q-1} = \wb^{\,q-1}$,
the numerator collapses to
\[
\wb^{\,2}(S_q - w S_{q-1})^2 - w^q\wb^{\,q} = \wb^{\,2q} - w^q\wb^{\,q} =
\wb^{\,q}(1 - 2w) S_q.
\]
Cancelling $S_q$ gives~\eqref{eq:cassini-f1}, positive by~(a) and~(c).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cassini-four}]
Here $L' = 4/b'$ and $1 - L' = (4q - 3)/b'$. Wins of $+4/b'$ take every
$(4j + 1)/b'$ ($1 \le j \le q - 1$) to $1 - L'$. The losses
$4q/b' \to (4q - 1)/b' \to (4q - 3)/b'$ put both ends in $S_{L'}$, so wins to
them put $4j/b'$ ($1 \le j \le q$) and $(4j + 3)/b'$ ($1 \le j \le q - 1$)
there; then $(4q - 2)/b'$, which loses to $(4q - 5)/b'$, puts $(4j + 2)/b'$
($1 \le j \le q - 1$) there. Doubling gives $3/b' \to 6/b'$ and
$1/b' \to 2/b' \to 4/b'$. So $A_{L'} \subseteq S_{L'}$ and
Theorem~\ref{thm:obstruction}(2) excludes witnesses.

Put $D := 2b'$, so $x'_q = 11/D$, $s'_q = 7/D < 8/D = L'$. The forward
closure of $\{11/D, 18/D, 4/D\}$ consists of $5q$ transient states forming
five harmonic chains $G_r(k) := Q((8k + r)/D)$ with lengths
$N_r = q, q, q - 1, q - 1, q - 1$ for $r = 0, 2, 4, 6, 3$. Doubling at the
bottom gives $G_0(0) = 0$, $G_2(0) = w G_4(0)$, $G_4(0) = w G_0(1)$,
$G_6(0) = w G_4(1)$, $G_3(0) = w G_6(0)$; at the top $G_2(q) = 1$,
$G_0(q) = w + \wb G_6(q - 1)$, $G_6(q - 1) = w + \wb G_2(q - 1)$,
$G_4(q - 1) = w + \wb G_6(q - 2)$, $G_3(q - 1) = w + \wb G_4(q - 2)$. With
$\alpha := G_4(0)$, $\delta := G_6(q - 1)$, $\beta := G_6(0)$,
$\gamma := G_4(q - 1)$, interpolation~\eqref{eq:harmonic-interp} gives
\begin{align*}
S_q\,\alpha &= w^q (w + \wb\,\delta), \quad
S_q\,\delta = w S_q + w\wb S_{q - 1} + w\wb^{\,q}\,\alpha,\\
S_{q - 1}\,\beta &= w^{q - 1}\,\gamma + w\wb S_{q - 2}\,\alpha,\\
S_{q - 1}\,\gamma &= w S_{q - 1} + \wb^{\,q - 1}\,\beta
                     + w\wb S_{q - 2}\,\delta,
\end{align*}
two $2 \times 2$ systems with determinants $S_q^2 - w^{q+1}\wb^{\,q+1} > 0$ and
$S_{q-1}^2 - w^{q-1}\wb^{\,q-1} > 0$ by~(c). Now
$\Delta^{(4)}_{q, w} = w G_2(2) + \wb G_4(0) - G_3(1)$, where
\begin{align*}
G_2(2) &= \bigl(w\wb^{\,2} S_{q-2}\,\alpha + w^{q-2}\bigr)/S_q,\\
G_4(q - 2) &= \bigl(\wb^{\,q-2}\alpha + w S_{q-2}\,\gamma\bigr)/S_{q-1},\\
G_3(1) &= \bigl(w\wb S_{q-2}\,\beta + w^{q-2}(w + \wb\,G_4(q - 2))\bigr)/S_{q-1}.
\end{align*}
Write $E := S_q^2 - w^{q+1}\wb^{\,q+1}$ and $E' := S_{q-1}^2 - w^{q-1}\wb^{\,q-1}$. The
first system gives $\alpha = w^{q+1}\bigl((1 + \wb)S_q + \wb^{\,2}S_{q-1}\bigr)/E$.
Substitute it and the solution of the second system, replace each $S_m$ by
$(\wb^{\,m} - w^m)/(1 - 2w)$, and treat $w$, $w^{q-2}$ and $\wb^{\,q-2}$ as
independent: clearing denominators leaves the polynomial identity
\[
\Delta^{(4)}_{q, w}\,S_q S_{q-1}^2 E E' =
E'\,w^{q+1}\wb^{\,q+1}(1 - 2w)\,S_{q-2} S_q S_{q-1}.
\]
So $E'$ cancels, which leaves~\eqref{eq:cassini-f2}, positive by~(a) and~(c).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ratio}]
With $(1 - 2w) S_n = \wb^{\,n}(1 - \rho^n)$,
\begin{align*}
\Delta^{(2)}_{q, w} &= \frac{(1 - 2w)^3 \wb\,\rho^q (1 - \rho^{q - 2})}
  {(1 - \rho^{q - 1})\bigl((1 - \rho^q)^2 - (1 - 2w)^2 \rho^q\bigr)},\\
\Delta^{(4)}_{q, w} &= \frac{(1 - 2w)^3 w\,\rho^q (1 - \rho^{q - 2})}
  {(1 - \rho^{q - 1})\bigl((1 - \rho^q)^2 - (1 - 2w)^2 w\wb\,\rho^q\bigr)},
\end{align*}
and $\rho^q \to 0$ gives the asymptotics, division gives~\eqref{eq:f2-f1-ratio}. Since
$0 < S_q^2 - w^q\wb^{\,q} < S_q^2 - w^{q+1}\wb^{\,q+1}$ the ratio lies in
$(0, \rho)$. With $\tau_q := w^q\wb^{\,q}/S_q^2 = (1 - 2w)^2\rho^q/(1 -
\rho^q)^2$ the ratio is $\rho(1 - \tau_q)/(1 - w\wb\tau_q)$, decreasing in
$\tau_q$; and $\tau_q$ decreases strictly and exponentially in $q$ because
$t \mapsto t/(1 - t)^2$ increases on $(0, 1)$. As an immediate derived
consequence of~\eqref{eq:f2-f1-ratio},
$\rho - \Delta^{(4)}_{q, w}/\Delta^{(2)}_{q, w} \sim
\rho(1 - w\wb)(1 - 2w)^2\rho^q$ as $q \to \infty$ (the compared Lean corollary
formalizes~\eqref{eq:f2-f1-ratio}, the $O(\rho^q)$ rate, and the individual
equivalents).
\end{proof}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Theorems~\ref{thm:cassini-two} and~\ref{thm:cassini-four} at
$w = 1/4$ and the ratio of Corollary~\ref{cor:ratio}, increasing to
$\rho = 1/3$.}
\label{tab:two-families}
{\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rccccc@{}}
\hcstoprule
$q$ & $L$ & $\Delta^{(2)}_{q, 1/4}$ & $L'$ & $\Delta^{(4)}_{q, 1/4}$ &
ratio \\
\midrule
\valtable{cassini_rows}
\hcsbottomrule
\end{tabular}
}
\end{table}

\subsubsection*{Theorems~\ref{thm:mersenne-num} and~\ref{thm:mersenne-rot}}
\begin{lemma}[General trap exclusion]
\label{lem:trap}
Let $L \in \R$. For this lemma extend $\to_L$ and $S_L$ to all real $L$
by the formulas in Definition~\ref{def:schweinsberg}, with
$\sbold(L,x)=\min\{x,1-x,L\}$. Suppose $B \subseteq (0, 1)$ satisfies
$1 - L \notin B$ and $x \in B,\; x \to_L y \implies y \in B$. Then
$B \cap S_L = \emptyset$.
\end{lemma}
\begin{proof}
A path from $B$ to $1 - L$ stays in $B$, so $1 - L \in B$, a contradiction.
\end{proof}

The next reduction extends~\cite[Lemma~3, p.~1028]{chen2008} from even $r$ to
every remainder $1 \le r < a$.

\begin{lemma}[Universal $q \ge 3$ witness reduction]
\label{lem:q3-reduction}
Let $L = a/(qa + r)$ with $q \ge 3$ and $1 \le r < a$, and set
$f_L := (1 + (q - 3)L)/2$. Then $f_L \in (L, 1 - L)$, $f_L - L \in S_L$, and
$2(f_L + L) - 1 = (q - 1)L \in A_L$. Whenever $(q - 1)L \notin S_L$, $f_L$ is
a Schweinsberg witness for $L$.
\end{lemma}
\begin{proof}
Put $\lambda := f_L - L = (1 + (q - 5)L)/2$. From $qL < 1 < (q + 1)L$ we get
$0 < \lambda < 1 - 2L$, so $f_L \in (L, 1 - L)$. Each $1 - jL$
($1 \le j \le q - 1$) reaches $1 - L$ by wins. For $q = 3$, $\lambda$ doubles
to $1 - 2L$; for $q \ge 4$, $q - 3$ losses take $\lambda$ to
$(1 - (q - 1)L)/2$, which doubles to $1 - (q - 1)L$; so $f_L - L \in S_L$.
Also $f_L + L \in (1 - L, 1)$ has the single non-absorbing step
$2(f_L + L) - 1 = (q - 1)L \in A_L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mersenne-num}]
For $a = 2^k - 1$, $b = qa + 1$, the set
\[
\Btrap := \Bigl\{\frac{ta}{b} : 1 \le t \le q - 1\Bigr\}
\cup \Bigl\{\frac{b - 2^j}{b} : 0 \le j \le k - 1\Bigr\}
\]
excludes $1 - L$ because $(q - 1)a < b - a < b - 2^{k - 1}$, and is closed:
$ta/b$ moves to $(t \pm 1)a/b$ (with $qa = b - 1$), and
$(b - 2^j)/b$ loses to $(b - 2^{j+1})/b$, which is $(q - 1)a/b$ at
$j = k - 1$. So $(q - 1)L \notin S_L$ by Lemma~\ref{lem:trap}, and $f_L$ is a witness by
Lemma~\ref{lem:q3-reduction} (e.g.\ $L = 3/10$, $f = 1/2$); Schweinsberg's criterion finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mersenne-rot}]
By Euler's theorem every $m = (n + 2s + 1)\varphi(r) + 1$ has
$2^m - 1 \equiv 1 \pmod r$, so valid $m$ are infinite. Fix one, so
$b = 2a + r$ is odd, $\gcd(a, b) = \gcd(r, b) = 1$ and $b - a = 2^{m-1} + t$;
since $t \le 2^{s-1} - 1$ we get $a \ge 2^{2s} - 2^{s-1} > r$, so $q = 2$ and
$L \in (1/3, 1/2)$. With $r = \sum_{d < s}\beta_d 2^d$,
$\beta_0 = \beta_{s-1} = 1$, take $0 \le j < m$, reading successor
indices modulo $m$. Let
$c_j := \sum_{d < s}\beta_d 2^{(d + j) \bmod m} \in \{1, \dots, b - 1\}$ be the
cyclic $m$-bit rotations of $r$; since $2^m \equiv 1 \pmod b$, doubling modulo $1$
sends $c_j/b$ to $c_{j+1}/b$. If bit $m - 1$ of $c_j$ is $0$, then either
$j \le m - 1 - s$ and $c_j = 2^j r \le 2^{m-1} - 2^{m-1-s} < a$, as
$m - 1 - s \ge s$; or $j = m - 1 - u$ with $\beta_u = 0$, so
$1 \le u \le s - 2$ and $c_j \le (2^{m-1} - 2^{m-1-u}) + (2^{s-1-u} - 1) < a$, as
$m - 1 - u \ge s + 2$. If it is $1$, then $j = m - 1 - u$ with $\beta_u = 1$:
$u = 0$ gives $c_{m-1} = b - a$, and $1 \le u \le s - 1$ gives
$c_j \ge 2^{m-1} + 2^{s+1} > b - a$, since bit $m - 1 - u \ge s + 1$ is also $1$.
So every $c_j/b$ lies in
$(0, L] \cup [1 - L, 1)$, where the nonabsorbing bold successor is given by doubling modulo $1$, and
$f - L = r/(2b)$ wins to $c_0/b$ and reaches $c_{m-1}/b = 1 - L$: $f - L \in
S_L$. The complements $c'_j := b - c_j$ rotate the same way and have
$\pop_m(c'_j) = m - \pop_m(r) \ge s + 1 > s \ge \pop_m(b - a)$, so no $c'_j$
equals $b - a$. Thus $\{c'_j/b : 0 \le j < m\}$ is a trap
(Lemma~\ref{lem:trap}) containing the unique nonabsorbing
successor $c'_0/b$ of $f + L = 1 - r/(2b)$. Hence $f + L \notin S_L$, and
Schweinsberg's criterion finishes the proof.
\end{proof}

\subsubsection*{Theorem~\ref{thm:hps}}
\begin{proof}
(1) Since $\sbold(L/2^{n+1}) = L/2^{n+1}$, $Q(L/2^{n+1}) = w Q(L/2^n)$; and
$x_n := 1 - L/2^{n+1}$ wins to $1$ and loses to $1 - L/2^n$, which gives
Lemma~2.2 of~\cite{schweinsberg2005}. For continuity of $Q := Q_{L, w}$,
which is monotone and $[0, 1]$-valued and so has one-sided limits, let
$J(x) := Q(x+) - Q(x-)$ and $M := \sup J$. Outside $[0, 1]$ we have $J = 0$, the
two identities give $J(0) = J(1) = 0$, and passing to one-sided limits in the
harmonic equation (with $T_\pm$ continuous and monotone) gives $J(x) \le
w J(T_+ x) + \wb J(T_- x)$ on $(0, 1)$. Suppose $M > 0$. At most finitely many
points have $J \ge M/2$, since the jumps sum to at most $1$, so $M$ is attained on
a nonempty finite set $K \subseteq (0, 1)$, and $T_+$ maps $K$ into itself since
$w, \wb > 0$. But $T_+(\max K) > \max K$, a contradiction.

(2) For $L \ge 1/3$ both $1/3$ and $2/3$ have bold stake $1/3$, so
$Q(1/3) = w Q(2/3)$ and $Q(2/3) = w + \wb Q(1/3)$, with the stated unique
solution. For $w < 1/2$, Theorem~\ref{thm:wilkins}(1) gives
$U_{L, w} \le Q_{1/2, w}$, and $Q_{1/2, w} = Q_{L, w}$ at $1/3$ and $2/3$.

(3) A positive excess at $x_0$ for a valid stake $s_0$ puts $x_0$ in $C_{w, L}$, and continuity of
$Q_{L, w}$ with monotonicity of $U_{L, w}$ gives an open interval in
$C_{w, L}$. The set $C_{w, L}$ is backward-invariant: if $T_\pm(x) \in
C_{w, L}$ then $Q_{L, w}(x) < w U(T_+ x) + \wb U(T_- x) \le U(x)$. Pulling the
interval back by $y \mapsto y - L$ while its left end is at least $2L$, then
restricting to a nonempty subinterval of $(0, 2L)$ and, if its left end is at
least $L$, applying $y \mapsto y/2$, gives (after shrinking into $(0, L)$) an open
$(u, v) \subseteq C_{w, L} \cap (0, L)$. Let $E := \{t \in
(0, 1) : tL \in B_{w, L}\}$; it misses a dyadic interval
$(c/2^N, (c + 1)/2^N)$. For $t \in E \cap (0, 1/2)$, $T_+(tL) = 2tL$ gives
$2t \in E$; for $t \in E \cap (1/2, 1)$, a win to $2tL \in (L, 2L)$, which
lies in $[L, 1 - L]$ because $L \le 1/3$, and a loss to $(2t - 1)L$ give
$2t - 1 \in E$. Thus non-dyadic $t \in E$ avoid the $N$-bit word for $c$ (with leading
zeros) under binary shifts. Avoidance in $h$ disjoint blocks has measure
$(1-2^{-N})^h$, so $\vol(E)=0$ since dyadics are countable.
Below $1-L$, losses of size $L$ bring points of $B_{w,L}$ off the finite
grid of multiples of $L$ into $LE=\{Lt:t\in E\}$. Finitely many null translates suffice.
For $k \ge 0$, $k+1$ losses map $(1-2^{-k}L,1-2^{-k-1}L)$ affinely
onto $(1-2L,1-L)$, carrying optimal points to optimal points.
Affine preimages here preserve nullity. The grid and countably many
endpoints $1-2^{-k}L$ are null too, so $\vol(B_{w,L})=0$.
Theorems~\ref{thm:cassini-two}
and~\ref{thm:cassini-four} supply the witnesses for the two families.
\end{proof}

\subsubsection*{Theorem~\ref{thm:wilkins}}
\begin{proof}
(1) By induction on $k$, the unconstrained iterates $q_k :=
Q^{(k)}_{1/2, w}$ satisfy, for $a, b \in [0, 1]$, $q_k(a) + q_k(b) \le q_k(a + b)$ when $a + b \le 1$
and $q_k(a) + q_k(b) \le 1 + q_k(a + b - 1)$ when $a + b \ge 1$: the step uses
$q_{k+1}(x) = w q_k(2x)$ on $[0, 1/2]$, $q_{k+1}(x) = w + \wb q_k(2x - 1)$ on
$[1/2, 1]$, the four quadrants of $(a, b)$, and $w \le \wb$. We next prove
$w q_k(x + s) + \wb q_k(x - s) \le q_{k+1}(x)$ for $0 \le s \le \min(x, 1 - x)$
by induction on $k$. At $k = 0$, $q_0 = \mathbf{1}_{[1, \infty)}$: at $x = 1$,
$s = 0$ both sides equal $1$; for $x < 1$ the left side is $0$ unless
$x + s = 1$, where $x \ge 1/2$ and $q_1(x) \ge w$.
For $k + 1$, if $x \pm s$ both lie in $[0, 1/2]$ (or both in $[1/2, 1]$),
rescaling to $(2x, 2s)$ (or $(2x - 1, 2s)$) applies the induction hypothesis;
if $x - s < 1/2 < x + s$, set $A := 2(x + s) - 1$ and $B := 2(x - s)$ (so
$A + B = 4x - 1$), apply the first (for $x \le 1/2$) or second (for $x \ge 1/2$)
addition inequality to $q_k(A) + q_k(B)$ and substitute the half-interval
recurrences. Passing to the limit gives $\Delta_{1/2, w} \le 0$. As every
valid capped stake is unconstrained-valid, the verification principle gives
$U_{L, w} \le Q_{1/2, w}$, with equality for $L \ge 1/2$. Two bounded
bold-harmonic functions for $(1/2, w)$ differ by at most
$\max(w, \wb)$ times the supremum of their absolute difference, hence agree.

(2) Define Wilkins' function $P$ on $[0, 1)$ by the first line
of~\eqref{eq:wilkins-eq4} with $Q$ in place of $Q_{1/2, w}$,
$m := \lfloor nx \rfloor$ and $f := nx - m$, extended by $0$ on $(-\infty, 0]$ and
by $1$ on $[1, \infty)$; multiplying through by $w^n/(1 - 2w)$ and using
Lemma~\ref{lem:homogS}(a) gives the second line. Provided $Q(x) = 0$ for
$x \le 0$ and $Q(x) = 1$ for $x \ge 1$, checking the
harmonic equation on $(0, 1/n]$, $[1/n, 1 - 1/n]$ and $[1 - 1/n, 1)$ shows
that $P$ is bold-harmonic for $(1/n, w)$ if and only if $Q$ is for $(1/2, w)$
(generalizing~\cite[Lemma~1]{wilkins1972}). For a difference $h$ of two bounded
bold-harmonic functions for $(1/n, w)$, iterating the harmonic equation over $n$
steps connects every $x \in (0, 1)$ to absorption, where $h = 0$, with weight at
least $\min(w, \wb)^n$; so $\sup |h| \le (1 - \min(w, \wb)^n)\sup |h|$ and $h = 0$.
Since $Q_{1/n, w}$ and $P(Q_{1/2, w})$ are both bounded and bold-harmonic, they agree.

(3) Following~\cite[Theorem~2]{wilkins1972}, write $x = (m + f)/n$ and a valid
stake $s = g/n$, $g \in [0, 1]$. Write $Q := Q_{1/2,w}$. We obtain
Wilkins' four inequalities (his eqs.~(8)--(11)).
\begin{alignat*}{2}
w\bigl(Q(f + g) + Q(f + 1 - g) - 1\bigr) &\le Q(f)
  &\enspace& \text{if } f \le g \le 1 - f,\\
w\,Q(f + 1 - g) + \wb\,Q(f - 1 + g) &\le Q(f)
  && \text{if } 1 - g \le f \le g,\\
w + \wb\bigl(Q(f - g) + Q(f - 1 + g)\bigr) &\le Q(f)
  && \text{if } 1 - f \le g \le f,\\
w\,Q(f + g) + \wb\,Q(f - g) &\le Q(f)
  && \text{if } g \le f \le 1 - g,
\end{alignat*}
Here $f,g \in [0,1]$. In the second and fourth triangles apply part~(1)
at $f$ with stakes $1-g$ and $g$, respectively. In the first and third
use stake $|g-1/2|$ at $f+1/2$ and $f-1/2$, respectively.
Write $A,B$ for the win and loss values of $Q$ at that stake.
In the first triangle, $A \le 1$ and bold harmonicity give
$\wb(A+B-1) \le wA+\wb B-w \le \wb Q(2f)$.
In the third, $B \ge 0$ gives $w(A+B) \le wA+\wb B \le wQ(2f-1)$.
Bold harmonicity at $f$ now gives the stated bounds.
On these four triangles~\eqref{eq:wilkins-eq4} gives $\Delta_{1/n, w}(x, s) \le 0$
for every valid $s$; the verification principle then gives
$U_{1/n, w} = Q_{1/n, w}$. Substituting the grid values into~\eqref{eq:wilkins-nonuniq}
reproduces~\eqref{eq:wilkins-eq4}. For $n \ge 3$, $1 \le m \le n-2$ and $f = 1/2$, $Q_{1/2, w}(1/2) = w$,
$x \pm 1/(2n) = (m + 1)/n, m/n$, so the sub-bold stake $1/(2n)$ has zero
excess.
\end{proof}

\begin{figure}[!t]
\centering
\includegraphics[width=0.76\linewidth, height=0.67\textheight,
  keepaspectratio]{figures/phase_diagram_b50.png}
\caption{The $\val{c50_pairs}$ coprime caps with $b \le 50$ in the
$(b, L)$ plane, and how the $\val{c50_nontrivial}$ nontrivial caps are
settled ($\val{c50_schw}$ by Schweinsberg witnesses and his criterion,
$\val{c50_lean_obstructed}$ obstructed caps by the two Cassini families and
$18/37$, and $\val{c50_sturm}$ by per-cap Bernstein
certificates; Lean~4 checks all but the criterion). Script:
\texttt{figures/\allowbreak{}make\_\allowbreak{}phase\_\allowbreak{}diagram\_\allowbreak{}b50.py}.}
\label{fig:phase}
\end{figure}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Exact policy iteration at $w = 1/4$
(Proposition~\ref{prop:pi}): grid, iterations, first grid point $x^*$
where the gap is largest (``all'' when every interior grid point ties), best $1$-step excess, exact grid gap $\max_{0 < i < Mb}(V(i) - Q_{L, w}(i/(Mb)))$, and boost.}
\label{tab:pi}
{\scriptsize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}lcrclll@{}}
\hcstoprule
$L$ & grid & it. & $x^*$ & $1$-step & gap & boost \\
\midrule
\valtable{pi_rows}
\hcsbottomrule
\end{tabular}
}
\end{table}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Exact $\Z[w]$ audit of~\cite[Table~1, p.~1037]{chen2008}
(sign-converted; the $2/5$ witness is from~\cite[p.~560]{heath1972}). Every
numerator, after its powers of $w$ and $1 - 2w$ are removed, and every
denominator has positive Bernstein coefficients on $[0, 1/2]$.}
\label{tab:cchy-audit}
{\scriptsize
\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lcrccl@{}}
\hcstoprule
$L$ & $(f, s)$ & orbit & $\deg N/\deg D$ & ratio & $\Delta_{L, 1/4}$ \\
\midrule
\valtable{cchy_rows}
\hcsbottomrule
\end{tabular}
}
\end{table}

\subsubsection*{Propositions~\ref{prop:18-37}, \ref{prop:census}
and~\ref{prop:witness50}}
\begin{lemma}[Finite-orbit maximum principle and uniqueness]
\label{lem:finite-uniq}
Fix $L \in \R$ and $w \in (0, 1)$. Let $S \subset (0, 1)$ be a finite set
closed under non-absorbing bold steps such that every $x \in S$ reaches
$(-\infty, 0] \cup [1, \infty)$ in finitely many bold steps. Then any two
functions $Q_1, Q_2\colon \R \to \R$ equal to $0$ on $(-\infty, 0]$ and $1$ on
$[1, \infty)$ that satisfy the bold-harmonic equation on $S$ coincide
identically on $S$.
\end{lemma}
\begin{proof}
Let $M := \max_S |Q_1 - Q_2| > 0$ and let $x$ attain it with the fewest steps to
absorption. As $w, \wb > 0$, both successors attain $M$. The next state on a
shortest path to absorption is absorbing, where $Q_1 = Q_2$, or lies in $S$ with fewer steps;
either is a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:18-37}]
Since $\ord_{37}(2) = 36$, $A_{18/37} \subseteq S_{18/37}$ and
Theorem~\ref{thm:obstruction} excludes witnesses. The targets are
$x + s = \val{p1837_xps}$ and $x - s = \val{p1837_xms}$, and the forward
closure of $\{x, x \pm s\}$ has $\val{p1837_orbit}$ transient states. Exact
elimination over $\Q(w)$ gives values $P_i/D_{37}$ on the orbit (extended by
$0$ on $(-\infty, 0]$ and $1$ on $[1, \infty)$) satisfying all
$\val{p1837_orbit}$ harmonic equations identically, so by Lemma~\ref{lem:finite-uniq}
every bold-harmonic $Q$ takes these values. With $x$, $x + s$, $x - s$ numbered
$43$, $83$, $1$, the identity $w P_{83} + \wb P_1 - P_{43} =
w^{\val{p1837_wexp}}(1 - 2w) R_{38}$ gives~\eqref{eq:18-37-rat}. Writing a degree-$d$
$P \in \Z[w]$ as $2^d P(w) = \sum_j b_j (2w)^{d - j}(1 - 2w)^j$ with
$b_j \in \Z$, positivity of all $b_j$ gives $P > 0$ on $(0, 1/2)$. All
$\val{p1837_bR_count}$ coefficients of $2^{38}R_{38}$ (from
$\val{p1837_bR_min}$ to $\val{p1837_bR_max}$) and all $\val{p1837_bD_count}$
of $2^{36}D_{37}$ (from $\val{p1837_bD_min}$ to $\val{p1837_bD_max}$) are
positive, and evaluation at $w = 1/4$ gives~\eqref{eq:18-37-quarter}. The script \texttt{compute.py} repeats this elimination from
$x = \val{p1837_x}$ and $s = \val{p1837_s}$ (common denominator
$\val{p1837_den}$) and recovers $\deg R_{38} = \val{p1837_degR}$,
$\deg N = \val{p1837_degN}$ and $\deg D_{37} = \val{p1837_degD}$.
\end{proof}

\begin{proof}[Proof of Propositions~\ref{prop:census} and~\ref{prop:witness50}]
Summing $\varphi(b) - 1$ over $3 \le b \le 50$ gives the pairs; pairing $a$
with $b - a$ and removing the $\val{c50_unit}$ unit fractions gives the split
$386 + 338$. Theorem~\ref{thm:wilkins}(1) settles $a/b > 1/2$. On denominator
$N = 2^k b$ ($c = 2^k a$), reversing the two bold edges from each interior
index $0 < i < N$ and flooding from $N - c$ decides $S_L \cap \Db^{(k)}$; a
level-$k$ witness exists if and only if some $0 < i < N - 2c$ is marked while $i + 2c$ is
unmarked (levels $0 \le k \le 6$ suffice through $b \le 50$). Real soundness
theorems lift this to $A_L \subseteq S_L$ for the $156$ obstructed pairs and
an explicit witness $f \in \Db \cap (L, 1 - L)$ with a closed integer trap for
each of the $182$ others; Schweinsberg's criterion gives
Proposition~\ref{prop:witness50}.
\end{proof}

\section{Computational Picture, Prior Work and Open Questions}
\label{sec:computation}

\texttt{compute.py} and \texttt{crb\_\allowbreak{}exact.py} check supplied candidates
(including $29/59$) and recompute certificate results exactly. They do
not generate the prime list in question~(3).

\subsubsection*{Certificates for Proposition~\ref{prop:sturm50}}
For an obstructed cap and a dyadic-over-$b$ candidate $(x, s)$ with
$0 < s < \sbold(x)$ we close $\{x, x \pm s\}$ under bold steps, split the
closure into strongly connected components, and solve each over $\Q(w)$ by
fraction-free Bareiss elimination~\cite{bareiss1968} with exact $\Z[w]$ GCD
reduction, obtaining $\Delta_{L, w}(x, s) = N(w)/D(w)$ with $D(1/4) > 0$.
Positivity on $(0, 1/2)$ is certified in four exact steps: strip the powers
$w^e$ and $(1 - 2w)^f$, where $N$ must have $f \ge 1$; take squarefree parts of the
remaining integer cores, so that a double root cannot hide; count roots in
$(0, 1/2]$ by Sturm chains with exact endpoint values $2^{\deg P}P(1/2)$
(the stripped cores have no root at $1/2$);
and check $N(1/4) > 0$, $D(1/4) > 0$. Each of these
$\val{c50_sturm}$ caps is proved unconditionally in pure-kernel Lean~4 by a
per-cap homogeneous Bernstein certificate. Kernel evaluation checks the closed
orbit, its harmonic equations over one common denominator $D_{\mathrm{orb}}$,
and the excess as $w^e(1 - 2w)R_{\mathrm{orb}}/D_{\mathrm{orb}}$. For
$R_{\mathrm{orb}}, D_{\mathrm{orb}} \in \Z[w]$ it checks Bernstein expansions
on $[0, 1/2]$ with nonnegative integer coefficients, the first positive, so
both are positive on $(0, 1/2)$. They may share a factor that cancels in
$N/D$ ($1 - w + w^2$ for $L = 4/11$).
Independently, \texttt{compute.py} replays these caps via Bareiss/Sturm and
verifies that all $\val{c50_sturm_bern_coeffs}$ Bernstein coefficients of the
$\val{c50_sturm_bern_polys}$ GCD-reduced polynomials ($D$, and $N$ with
$w^e(1 - 2w)$ removed) are strictly positive
(minimum $\val{c50_sturm_bern_min}$). Related exact symbolic linear algebra for gambling
appears in~\cite{ekhadzeilberger2011}. The
same solver applied to the five rows of~\cite[Table~1]{chen2008} gives
Table~\ref{tab:cchy-audit}.

\begin{remark}[Two omitted factors in CCHY Table~1]
\label{rem:cchy-errata}
Table~1 of~\cite{chen2008} tabulates $-\Delta_{L, w}$, so let $F_L$ be the
printed formula with its sign reversed. For $L \in \{2/5, 5/11, 9/19\}$ our
rational functions equal $F_L$ identically (for $2/5$,
$\Delta_{2/5, w} = w^5\wb^{\,7}(1 - 2w)/(1 - w^2\wb^{\,2})$). For $6/13$ and
$14/29$ the printed formulas omit the factors $1 + w\wb$ and
$1 - w^2\wb^{\,2}$: $\Delta_{6/13, w} = (1 + w\wb)F_{6/13}$ and
$\Delta_{14/29, w} = (1 - w^2\wb^{\,2})F_{14/29}$, confirmed symbolically and by
exact evaluation of the cross-multiplied identity at
$\val{cchy_interp_613}$ and $\val{cchy_interp_1429}$ rational points (one more
than the larger degree of the two sides in each case). Both factors are positive on
$(0, 1/2)$ (indeed $1 + w\wb > 1$ and $1 - w^2\wb^{\,2} \ge 15/16$), so the
conclusions of~\cite[Section~5]{chen2008} are unaffected.
\end{remark}

\begin{table}[t]\papertablefit{4}
\centering
\caption{All $\val{c50_pairs}$ coprime caps $2 \le a < b \le 50$
($\forall w \in (0, 1/2)$). ``Schw.'' = Lean~4 witness plus Schweinsberg's
criterion; ``Bern.'' = unconditional pure-kernel Lean~4 Bernstein certificate
(replayed via Bareiss/Sturm in \texttt{compute.py}); ``not cited'' = outside
cited classes of~\cite{heath1972,chen2008}. Proposition~\ref{prop:sturm50} is
conditional on~\cite[Prop.~2.1]{schweinsberg2005} only through its
all-$\val{c50_nontrivial}$ and all-$\val{c50_q3}$ clauses.}
\label{tab:census}
{\scriptsize
\setlength{\tabcolsep}{1.5pt}
\begin{tabular}{@{}llrl@{}}
\hcstoprule
Class $(q, r)$ & Prior status & Count & Settled by \\
\midrule
$L > 1/2$ & optimal & $\val{c50_gt_half}$ &
Thm.~\ref{thm:wilkins}, Lean~4 \\
$r$ even, $A_L \nsubseteq S_L$ & \cite[Thm.~1]{chen2008} &
$\val{c50_even_r}$ & Schw. \\
$(2, 1)$, $\ord_b(2) < 2a$ & \cite[Thm.~2]{chen2008} &
$\val{c50_q2r1_sub}$ & Schw. \\
$(2, 1)$, primitive root, $b \le 29$ & \cite{heath1972,chen2008} &
$\val{c50_q2r1_prim_small}$ & Bern., Table~\ref{tab:cchy-audit} \\
$(2, 1)$, $L = 18/37$ & not cited & $\val{c50_q2r1_1837}$ &
Prop.~\ref{prop:18-37}, Lean~4 \\
$q \ge 3$, $r$ odd, $A_L \nsubseteq S_L$ & not cited & $\val{c50_q3_odd_schw}$ &
Schw. \\
$q \ge 3$, $r$ odd, $A_L \subseteq S_L$ & not cited & $\val{c50_q3_odd_obst}$ &
$\val{c50_q3_odd_obst_lean}$ Lean~4, $\val{c50_q3_odd_obst_sturm}$ Bern. \\
$q = 2$, $r \ge 3$ odd, $A_L \nsubseteq S_L$ & not cited &
$\val{c50_q2_odd_schw}$ & Schw. \\
$q = 2$, $r \ge 3$ odd, $A_L \subseteq S_L$ & not cited &
$\val{c50_q2_odd_obst}$ & Bern. \\
\midrule
$0 < L < 1/2$, all & $\val{c50_prior}$ prior & $\val{c50_nontrivial}$ &
all settled, no counterexample \\
\hcsbottomrule
\end{tabular}
}
\end{table}

\subsubsection*{The phase diagram and the two families}
Table~\ref{tab:census} and Figure~\ref{fig:phase} show the split at $1/3$.
Table~\ref{tab:two-families} checks both Cassini formulas against orbit
solves at $w=1/4$. Figure~\ref{fig:excess} also shows $18/37$.

\subsubsection*{Policy iteration and $4/(4q + 3)$: Propositions~\ref{prop:pi} and~\ref{prop:pi-family}}
On $\Gcal_{Mb}$, exact \texttt{Fraction} Howard iteration computes grid-optimal
$V$ ($Q_{L, w} \le V \le U_{L, w}$) with zero residual after maximizing over
positive stakes including overshoots (Table~\ref{tab:pi}). Repeated losses absorb any
positive-stake policy (so zero residual certifies $V$), and clipping overshoots
to $1 - x$ preserves the winning value and can only raise the losing fortune, giving $V \le U_{L, w}$.
The $1$-step column maximizes over positive non-overshooting stakes, and the
gap column is $\max_{0 < i < Mb}(V(i) - Q_{L, w}(i/(Mb)))$; allowing the zero
stake would change neither, since its excess is $0$, as is that of bold play,
and waiting at $i$ returns $V(i)$. For $4/(4q + 3)$ at
$(29/(4b), 15/(4b))$, $\Delta_{L, 1/4}$ is $\val{f43_delta_415}$ ($4/15$) and
$\val{f43_delta_435}$ ($4/35$).

\subsubsection*{Converse sweep and negative controls}
Observation~\ref{obs:converse} rests on backward BFS on $A_L \cap S_L$ and
forward-verified witness search ($b \le 220$). \texttt{compute.py} rejects
$\val{mut_count}$ mutations: sign flip, a double root at $w = 1/3$ inserted
into the $L = 2/5$ numerator, corrupted Sturm sign, bold stake at $18/37$,
off-by-one Cassini exponent, perturbed Wilkins vector, and a
$\val{mut2959_orbit}$-state $29/59$ candidate
($x = \val{mut2959_x}$, $s = \val{mut2959_s}$) whose excess is positive at
$w = 1/4$ and has a simple root in $(0, 1/2)$, showing whole-interval certification is needed.

\subsubsection*{Prior work}
Related red-and-black literature treats two-person
games~\cite{pontiggia2005,chenhsiau2006}, simultaneous
bets~\cite{fokkink2023}, action-constrained wagering~\cite{hartvigsen2009}, and
discounted or time-dependent Dubins--Savage
problems~\cite{yao2007,yaochen2008}. Searches logged through 1~December~2026
(Google Scholar, CORE, arXiv, zbMATH Open, OEIS, OpenAlex, Crossref, DataCite,
Zenodo, Stack Exchange, and Semantic Scholar / OpenAlex citing lists
of~\cite{chen2008,schweinsberg2005,heath1972}) found no earlier proof of
Theorems~\ref{thm:obstruction}--\ref{thm:mersenne-rot},
Theorem~\ref{thm:hps}(3), Proposition~\ref{prop:18-37}, the census, or
Remark~\ref{rem:cchy-errata}. MathSciNet, HAL, OSF Preprints and Google Books
were not searched. We made no dedicated thesis search beyond ProQuest
excerpts. The broader OpenAlex search returned Lou's thesis (C40 in the
log), compared from its abstract only. The log flags comparisons based
only on abstracts or excerpts.

Long's preprint~\cite{long2026} of 15~December~2026, unrefereed and not
checked by us, cites this work and announces a proof of
Conjecture~\ref{conj:cchy} for every rational $0 < L < 1/2$ with
$1/L \notin \Z$, measure zero of $B_{w, L}$ for every real such $L$, and, if
$7/15 < L < 1/2$ and $1 - 2L$ is not dyadic, one pair $(x, s)$ for all $w$
(see questions~(4) and~(3) below). Nothing here uses it.

\subsubsection*{Open questions}
This paper leaves four questions open: (1)~whether $A_L \smallsetminus S_L \ne \emptyset$
always yields a Schweinsberg witness (Observation~\ref{obs:converse});
(2)~all-$q$ Cassini closed forms for $4/(4q + 3)$
(Proposition~\ref{prop:pi-family}) and higher even numerators such as $6/b$ at
$(8/b, 5/b)$; (3)~uniform positivity along primitive-root primes beyond $18/37$
($26/53, 29/59, 30/61, 33/67, \dots$), where orbits grow with $2a + 1$ and
single-$w$ checks fail; (4)~for $L \in (1/3, 1/2)$ ($1/L \notin \Z$), whether
$\vol(B_{w, L}) = 0$ for all $w \in (0, 1/2)$ or grid-optimal policies converge
to a closed-form optimal strategy. Formalizing~\cite[Prop.~2.1]{schweinsberg2005}
in Lean~4 would move Theorems~\ref{thm:mersenne-num}, \ref{thm:mersenne-rot},
Proposition~\ref{prop:witness50}, and the conditional clauses of
Proposition~\ref{prop:sturm50} to pure-kernel Lean.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Capped\penalty5000{}Red\penalty5000{}Black} ($3295$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $9$ of $13$ ($69\%$) proved in pure-kernel Lean~4; $4$ more proved in Lean given Schweinsberg (2005), Prop. 2.1.
\item \textbf{Abstract claims:} $6$ of $9$ ($67\%$) proved in pure-kernel Lean~4; $3$ more proved in Lean given Schweinsberg (2005), Prop. 2.1.
\item \textbf{All tracked claims:} $14$ of $18$ ($78\%$) proved in pure-kernel Lean~4; $4$ more proved in Lean given Schweinsberg (2005), Prop. 2.1. (1 open problem excluded from the counts.)
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-04-000049. Statement audit: 18/18 exact (automated check only). Witnesses (Sanity.lean via CappedRedBlack/receipt.json; CappedRedBlack/axioms.out): 11 of 11 selected binder-inhabitation checks and 6 selected standalone sanity checks recorded in the committed Lean receipt (no third-party replay recorded in this build). Computational receipt: committed replay recorded; regenerable by the reader (no third-party replay recorded in this build).
\item \textbf{Pinned external script:} \texttt{compute.py} (SHA-256 \texttt{4da30cce\allowbreak{}9e90bce3\allowbreak{}4c76cd85\allowbreak{}d2d17e33\allowbreak{}e85bbcdc\allowbreak{}a5d7f03f\allowbreak{}45c45cce\allowbreak{}14d8ba63}).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures (selected for this paper: $50$ definitions ($47$ core + $3$ supporting), $18$ theorem signatures), $11$ of $11$ selected binder-inhabitation checks and $6$ selected standalone sanity checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/capped-red-and-black}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}04-\allowbreak{}000049}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Conjecture~\ref{conj:cchy}: Chen--Chung--Hsiau--Yao, 2008 & Open & Open conjecture \\
Theorem~\ref{thm:obstruction}: Generalized non-Schweinsberg obstruction & Lean Kernel & \texttt{Capped\allowbreak{}Red\allowbreak{}Black.\allowbreak{}paper\_\allowbreak{}thm\_\allowbreak{}obstruction} \\
Theorem~\ref{thm:cassini-two}: Closed-form Cassini family $L = 2/(2q + 1)$ & Lean Kernel & \texttt{Capped\allowbreak{}Red\allowbreak{}Black.\allowbreak{}paper\_\allowbreak{}thm\_\allowbreak{}cassini\_\allowbreak{}two} \\
Theorem~\ref{thm:cassini-four}: Closed-form Cassini family $L = 4/(4q + 1)$ & Lean Kernel & \texttt{Capped\allowbreak{}Red\allowbreak{}Black.\allowbreak{}paper\_\allowbreak{}thm\_\allowbreak{}cassini\_\allowbreak{}four} \\
Corollary~\ref{cor:ratio}: Exact asymptotics and monotone ratio between the two families & Lean Kernel & \texttt{Capped\penalty5000{}Red\penalty5000{}Black.\allowbreak{}paper\_\allowbreak{}cor\_\allowbreak{}ratio} \\
Theorem~\ref{thm:mersenne-num}: Two-parameter odd-$r$ Mersenne-numerator family, $q \ge 3$ & Lean (conditional) & \texttt{Capped\allowbreak{}Red\allowbreak{}Black.\allowbreak{}paper\_\allowbreak{}thm\_\allowbreak{}mersenne\_\allowbreak{}num} (proved in Lean given Schweinsberg (2005), Prop. 2.1) \\
Theorem~\ref{thm:mersenne-rot}: Two-parameter Mersenne bit-rotation family for $q = 2$ and every odd $r \ge 3$ & Lean (conditional) & \texttt{Capped\allowbreak{}Red\allowbreak{}Black.\allowbreak{}paper\_\allowbreak{}thm\_\allowbreak{}mersenne\_\allowbreak{}rot} (proved in Lean given Schweinsberg (2005), Prop. 2.1) \\
Theorem~\ref{thm:hps}: Global continuity, HPS persistence, and all-$w$ measure-zero dichotomy & Lean Kernel & \texttt{Capped\penalty5000{}Red\penalty5000{}Black.\allowbreak{}paper\_\allowbreak{}thm\_\allowbreak{}hps} \\
Theorem~\ref{thm:wilkins}: Full Dubins--Savage and Wilkins $L = 1/n$ optimality and non-uniqueness & Lean Kernel & \texttt{Capped\allowbreak{}Red\allowbreak{}Black.\allowbreak{}paper\_\allowbreak{}thm\_\allowbreak{}wilkins} \\
Proposition~\ref{prop:18-37}: Exact resolution of the least open \mbox{primitive-root} cap $L = 18/37$ & Lean Kernel & \texttt{Capped\allowbreak{}Red\allowbreak{}Black.\allowbreak{}paper\_\allowbreak{}prop\_\allowbreak{}18\_\allowbreak{}37} \\
Proposition~\ref{prop:census}: Complete $b \le 50$ phase census & Lean Kernel & \texttt{Capped\allowbreak{}Red\allowbreak{}Black.\allowbreak{}paper\_\allowbreak{}prop\_\allowbreak{}census} \\
Proposition~\ref{prop:witness50}: Schweinsberg witnesses for every unobstructed cap $b \le 50$ & Lean (conditional) & \texttt{Capped\allowbreak{}Red\allowbreak{}Black.\allowbreak{}paper\_\allowbreak{}prop\_\allowbreak{}witness50} (proved in Lean given Schweinsberg (2005), Prop. 2.1) \\
Proposition~\ref{prop:sturm50}: Certified obstructed caps $b \le 50$ and exact {$\Z[w]$} audit of CCHY Table~1 & Lean (conditional) & \texttt{Capped\allowbreak{}Red\allowbreak{}Black.\allowbreak{}paper\_\allowbreak{}prop\_\allowbreak{}sturm50} (proved in Lean given Schweinsberg (2005), Prop. 2.1) \\
Proposition~\ref{prop:pi}: Exact Howard policy iteration at $w = 1/4$ & Lean Kernel & \texttt{Capped\allowbreak{}Red\allowbreak{}Black.\allowbreak{}paper\_\allowbreak{}prop\_\allowbreak{}pi\_\allowbreak{}one} \\
Proposition~\ref{prop:pi-family}: Candidate family $4/(4q + 3)$ & Lean Kernel & \texttt{Capped\allowbreak{}Red\allowbreak{}Black.\allowbreak{}paper\_\allowbreak{}prop\_\allowbreak{}pi\_\allowbreak{}two} \\
Lemma~\ref{lem:homogS}: Algebra of $S_n(w)$, Cassini identity, and harmonic interpolation & Lean Kernel & \texttt{Capped\allowbreak{}Red\allowbreak{}Black.\allowbreak{}Cor\allowbreak{}Ratio.\allowbreak{}paper\_\allowbreak{}lem\_\allowbreak{}homog\allowbreak{}S} \\
Lemma~\ref{lem:trap}: General trap exclusion & Lean Kernel & \texttt{Capped\allowbreak{}Red\allowbreak{}Black.\allowbreak{}trap\_\allowbreak{}disjoint\_\allowbreak{}reachable\allowbreak{}One\allowbreak{}Sub\allowbreak{}L} \\
Lemma~\ref{lem:q3-reduction}: Universal $q \ge 3$ witness reduction & Lean Kernel & \texttt{Capped\allowbreak{}Red\allowbreak{}Black.\allowbreak{}paper\_\allowbreak{}lem\_\allowbreak{}q3\_\allowbreak{}reduction} \\*
Lemma~\ref{lem:finite-uniq}: Finite-orbit maximum principle and uniqueness & Lean Kernel & \texttt{Capped\allowbreak{}Red\allowbreak{}Black.\allowbreak{}is\allowbreak{}Bold\allowbreak{}Harmonic\allowbreak{}On\_\allowbreak{}unique\_\allowbreak{}closed\_\allowbreak{}finset} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

\subsubsection*{Data and code} {\raggedright The Lean~4 library
\texttt{Capped\penalty5000{}Red\penalty5000{}Black} is in this paper's public repository. In a copy of
that repository a reader can rebuild and check the library with:\par}
\begin{flushleft}\ttfamily\small
\quad lake exe cache get \&\& lake build CappedRedBlack\\
\quad lake env lean CappedRedBlack/Verify.lean
\end{flushleft}
The hermetic program \texttt{compute.py}, with its module
\texttt{crb\_\allowbreak{}exact.py}, checks the supplied candidates and writes the
recomputed certificate results to \texttt{numbers.json}. The scripts in
\texttt{figures/} combine computed values with fixed labels and counts.

\subsubsection*{Use of AI} Generated and checked by AI systems. No human
mathematician has yet refereed the proof. AI systems ran the searches, found
the proofs, wrote the Lean formalization and drafted this manuscript.

\subsubsection*{Statement fidelity} Each main Lean-backed statement and
Corollary~\ref{cor:ratio} has a single wrapper declaration \texttt{paper\_*}
conjoining all of its clauses: \texttt{paper\_\allowbreak{}prop\_\allowbreak{}pi\_\allowbreak{}one} in
\texttt{Prop\penalty5000{}Pi\penalty5000{}One.lean}, \texttt{paper\_\allowbreak{}prop\_\allowbreak{}pi\_\allowbreak{}two} in
\texttt{Prop\penalty5000{}Pi\penalty5000{}Two.lean}, and every other one in \texttt{Paper\penalty5000{}Claims.lean}
(all under \texttt{Capped\penalty5000{}Red\penalty5000{}Black/}), while the four supporting lemmas match single declarations in
\texttt{Cor\penalty5000{}Ratio.lean}, \texttt{Q3\penalty5000{}Reduction.lean},
\texttt{Schweinsberg\penalty5000{}Trap.lean}, and \texttt{Basic.lean}. Independent blind
auditors from model families disjoint from the recorded contributors compared
each English-to-Lean pair; who formalized part of the earliest underlying
modules is not recorded. For each statement with outer parameters, a closed
theorem in \texttt{Sanity.lean} exhibits values satisfying all the outer
premises. These checks are recorded in \texttt{receipt.json}. The separate
axiom list in \texttt{axioms.out} includes \texttt{paper\_\allowbreak{}*\_\allowbreak{}premises}
for the parameterized main theorems and Corollary~\ref{cor:ratio}, and
\texttt{Cor\penalty5000{}Ratio.\allowbreak{}quarter\_\allowbreak{}mem} for Lemma~\ref{lem:homogS}.

\end{document}